\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Odd-hole detection and perfection are definable in fixed-point logic without counting},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\FP}{\mathrm{FP}}
\newcommand{\FO}{\mathrm{FO}}
\newcommand{\ifp}{\mathrm{ifp}}
\newcommand{\Reach}{\mathrm{Reach}}
\newcommand{\Le}{\mathrm{Le}}
\newcommand{\Int}{\mathrm{Int}}
\newcommand{\Ev}{\mathrm{Ev}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\fr}{\mathrm{free}}
\newcommand{\len}[1]{\|#1\|}

\title{Odd-hole detection and perfection are definable\\ in fixed-point logic without counting}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A hole is an induced cycle of length at least four. The existence of an odd hole in a finite graph is definable in fixed-point logic without counting, by a sentence of width at most $13$; by the strong perfect graph theorem, perfection is definable too. So two finite graphs that satisfy the same first-order sentences with $13$ variables, in particular two not distinguished by the $12$-dimensional Weisfeiler--Leman algorithm, are both perfect or both imperfect. The sentence is read off the algorithm of Chudnovsky, Scott, Seymour and Spirkl: the published lemmas behind its shortest-path picks hold for every shortest path, and a condition relating vertices of different paths, for all choices of paths, is first-order in the sets of vertices on them. Variants, with no width bound claimed, define the presence of even holes, of odd holes of length at least $\ell$ (each fixed $\ell\ge5$), and of `pyramid or prism'.
\end{abstract}

\section{Introduction}

All graphs are finite and simple. A \emph{hole} of a graph $G$ is an induced subgraph that is a cycle of length at least four; it is \emph{odd} or \emph{even} according to its length. A graph is \emph{perfect} if in each of its induced subgraphs the chromatic number equals the clique number. By the strong perfect graph theorem of Chudnovsky, Robertson, Seymour and Thomas~\cite{CRST06}, a graph is perfect if and only if neither it nor its complement has an odd hole. Chudnovsky, Cornu\'ejols, Liu, Seymour and Vu\v{s}kovi\'c~\cite{CLSSV05} gave a polynomial-time algorithm that decides whether a graph or its complement has an odd hole, and left open the complexity of testing for an odd hole alone~\cite[Sect.~1]{CLSSV05}; Chudnovsky, Scott, Seymour and Spirkl~\cite{CSSS20} gave a polynomial-time algorithm for that.

We ask for a definition instead of an algorithm: a sentence that sees only adjacency, with no order on the vertices, and whose number of variables bounds what the Weisfeiler--Leman tests must see. A graph is a structure with one binary relation $E$. A property of graphs is \emph{definable} in a logic if one sentence of the logic is true in exactly the graphs with the property. Fixed-point logic $\FP$ extends first-order logic by inflationary fixed points (Section~\ref{sec:prelim}); it has no counting. Every $\FP$-definable property is decidable in polynomial time, but the truth of an $\FP$ formula is preserved by isomorphisms, so a definition cannot say ``pick a shortest path from $u$ to $v$'': it must treat all shortest paths alike. The algorithms above make such picks.

\begin{theorem}\label{thm:main}
There is an $\FP$ sentence $\varphi_{\mathrm{OH}}$ in the vocabulary $\{E\}$ such that:
\begin{enumerate}[(a)]
\item for every finite graph $G$, $G\models\varphi_{\mathrm{OH}}$ if and only if $G$ has an odd hole;
\item for every finite graph $G$, $G$ is perfect if and only if $G\not\models\varphi_{\mathrm{OH}}$ and $G\not\models\overline{\varphi}_{\mathrm{OH}}$, where $\overline{\varphi}_{\mathrm{OH}}$ is obtained from $\varphi_{\mathrm{OH}}$ by replacing every atom $E(x,y)$ by $x\ne y\wedge\neg E(x,y)$;
\item $\varphi_{\mathrm{OH}}$ is parameter-safe and has width at most $13$ (at most $13$ variables in use at each subformula, counting the parameters of enclosing fixed points; Definition~\ref{def:width}). Hence, if two finite graphs satisfy the same sentences of first-order logic with $13$ variables, then both have an odd hole or neither has, and both are perfect or neither is.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} The theorem holds for every finite graph, with adjacency as the only relation. Part~(c) is an upper bound: $13$ is the width of one sentence and is not shown to be least. First-order logic with $13$ variables is contained in the logic $C^{13}$ with counting quantifiers and $13$ variables, and two graphs satisfy the same sentences of $C^{13}$ exactly when the $12$-dimensional Weisfeiler--Leman algorithm, in the numbering of Cai, F\"urer and Immerman, does not distinguish them~\cite[Thm.~5.2]{CFI92}; so such graphs are both perfect or both imperfect. In the other direction, perfection is not determined by the sentences of $C^{3}$ (Proposition~\ref{prop:lower}), so the least $k$ for which the sentences of $C^{k}$ determine perfection satisfies $4\le k\le13$. The sentence expresses that an odd hole exists; this does not give a definition of an odd hole, and it does not give a first-order definition.

\paragraph{Idea of the proof.} The algorithm of~\cite{CSSS20} tests for three configurations (a $5$-hole, a jewel, a pyramid; Section~\ref{sec:odd}), then deletes a set of vertices determined by a guessed tuple and tests the rest for a \emph{clean} shortest odd hole. Its picks are shortest paths: in the pyramid test and in the clean-hole test, both from~\cite{CLSSV05}. The lemmas of~\cite{CLSSV05} that justify these picks state that \emph{every} shortest path may replace a given one. We therefore replace ``for the picked paths, the union is a pyramid (a hole)'' by ``for every choice of the paths''. The conditions that make a union of induced paths a pyramid or a hole relate vertices of two different paths, and for such conditions ``every choice of paths'' means ``all vertices lying on some shortest path'' (Lemma~\ref{lem:allpaths}); these sets, and the distances needed, are $\FP$-definable. The deleted set of~\cite{CSSS20} is already defined from all shortest paths at once.

\begin{theorem}\label{thm:further}
\begin{enumerate}[(a)]
\item For every fixed integer $\ell\ge5$ there is an $\FP$ sentence $\varphi_\ell$ such that for every finite graph $G$, $G\models\varphi_\ell$ if and only if $G$ has an odd hole of length at least $\ell$.
\item There is an $\FP$ sentence $\varphi_{\mathrm{EH}}$ such that for every finite graph $G$, $G\models\varphi_{\mathrm{EH}}$ if and only if $G$ has an even hole.
\item There is an $\FP$ sentence that holds in a finite graph $G$ if and only if $G$ contains a pyramid or a prism, and one that holds if and only if $G$ contains a prism and no pyramid.
\end{enumerate}
\end{theorem}

In (a) the sentence depends on $\ell$; with $\ell$ part of the input the problem is NP-hard~\cite[Sect.~1]{CSS21}, and $\FP$-definable properties are decidable in polynomial time. In (c), deciding whether a graph contains a prism is NP-complete~\cite[Sect.~8]{MT05}, so no $\FP$ sentence defines the presence of a prism in all finite graphs unless $\mathrm{P}=\mathrm{NP}$; `a prism and no pyramid' is `a pyramid or a prism, and no pyramid'. No bound on the width is claimed for the sentences of Theorem~\ref{thm:further}. Theorem~\ref{thm:main}(a) is an application of a general statement about algorithms that guess a bounded tuple and pick shortest paths (Theorem~\ref{thm:scheme}); Theorem~\ref{thm:further} is proved in Appendices~\ref{app:long}, \ref{app:even} and~\ref{sec:further} with the same lemmas: every pick of a shortest path works (Lemmas~\ref{lem:lpyr},~\ref{lem:clean}(b)) or is replaced by all picks (Lemma~\ref{lem:union}).

\paragraph{Credit and priority.} The strong perfect graph theorem is from~\cite{CRST06}. Every algorithm and structural lemma used is published: the pyramid and jewel tests and the shortest-path lemma for clean shortest odd holes are from~\cite[2.1, 2.2, 3.1, 3.2, 4.1]{CLSSV05}; the cleaning by $8$-tuples is from~\cite[Sect.~4]{CSSS20}; the algorithm for long odd holes is from~\cite{CSS21}; for even holes we use~\cite[2.5, 4.1--4.5]{CKS05} and~\cite[Lemmas~4--6]{CL22}; for pyramids and prisms,~\cite{MT05}. The observation that these correctness proofs cover every shortest path, Lemmas~\ref{lem:allpaths}, \ref{lem:exchange} and~\ref{lem:union}, Theorem~\ref{thm:scheme}, the sentences and the width bound are ours. To our knowledge, the definability of odd-hole detection and of perfection in fixed-point logic has not been stated before.

\section{Preliminaries}\label{sec:prelim}

For a graph $G$ and $S\subseteq V(G)$, $G[S]$ is the induced subgraph and $G-S=G[V(G)\setminus S]$. A \emph{path} of $G$ is an induced subgraph that is a path; its \emph{interior} is the set of its vertices other than its ends, and its \emph{length} $\len{P}$ is its number of edges. For an induced subgraph $K$ of $G$ and $s,t\in V(K)$, $d_K(s,t)$ is the distance in $K$ ($\infty$ if there is no path); a shortest $s$--$t$ path of $K$ is an induced subgraph of $K$, hence of $G$. The \emph{interval} $I_K(s,t)$ is the set of vertices lying on shortest $s$--$t$ paths of $K$, that is, the set of $z\in V(K)$ with $d_K(s,z)+d_K(z,t)=d_K(s,t)<\infty$. Two sets of vertices are \emph{anticomplete} if they are disjoint and no edge joins them.

\subsection{Fixed-point logic and width}
Formulas of $\FP$ are built from atoms $E(x,y)$, $x=y$ and $R(\bar y)$ ($R$ a relation variable, $\bar y$ a tuple of first-order variables) by $\neg,\wedge,\vee,\exists,\forall$ and the rule: if $\psi$ is a formula, $R$ a relation variable, $\bar x$ a tuple of distinct variables and $\bar t$ a tuple of variables, both of the arity of $R$, then $[\ifp_{R,\bar x}\,\psi](\bar t)$ is a formula, in which $R$ and $\bar x$ are bound. The free first-order variables of $\psi$ outside $\bar x$ are the \emph{parameters} of this fixed point, and $\psi$ is its \emph{body}. For fixed values of the parameters (and of the relation variables free in $\psi$), let $R_0=\emptyset$ and $R_{i+1}=R_i\cup\{\bar a:\psi(R_i,\bar a)\}$; the formula holds if $\bar t$ lies in $\bigcup_iR_i$. When $R$ occurs only positively in $\psi$, $\bigcup_iR_i$ is the least fixed point of $\psi$. A sentence has no free variables of either kind. See~\cite[Sect.~1.3]{Ott97}.

\begin{definition}\label{def:width}
An $\FP$ formula $\varphi$ is \emph{parameter-safe} if no parameter of a fixed point of $\varphi$ is bound, by a quantifier or as an argument variable of a fixed point, inside the body of that fixed point. For an occurrence $\theta$ of a subformula of a parameter-safe formula $\varphi$ let $P(\theta)$ be the set of parameters of all fixed points of $\varphi$ whose body contains $\theta$, and let $V(\theta)=\fr(\theta)\cup P(\theta)$, where $\fr(\theta)$ is the set of free first-order variables of $\theta$; if $\theta$ is the body of $[\ifp_{R,\bar x}\,\theta](\bar t)$, the variables $\bar x$ are added to $V(\theta)$. The \emph{width} of $\varphi$ is the maximum of $|V(\theta)|$ over all occurrences $\theta$.
\end{definition}

In words, $V(\theta)$ holds the variables whose values must be remembered at $\theta$. The parameters must be counted. The sentence $\forall x\forall y\,[\ifp_{R,x}(x=y\vee\exists w(E(x,w)\wedge R(w)))](x)$ defines connectivity; each of its subformulas has at most two free variables, and its width is $3$, attained at $E(x,w)\wedge R(w)$ with the parameter $y$ (compare~\cite[Example~1.31]{Ott97}).

Let $\FO^k$ be first-order logic restricted to formulas whose variables are among $x_1,\dots,x_k$ (variables may be reused), and $C^k$ its extension by counting quantifiers $\exists^{\ge m}x$~\cite[Sect.~3]{CFI92}.

\begin{lemma}\label{lem:inv}
Let $\varphi$ be a parameter-safe $\FP$ sentence of width at most $k$, and let $G,H$ be finite graphs that satisfy the same sentences of $\FO^k$. Then $G\models\varphi$ if and only if $H\models\varphi$.
\end{lemma}
This is the standard fact that fixed points over formulas with $k$ variables stay in the infinitary logic $L^k_{\infty\omega}$~\cite[Sect.~1.3.4, Lemmas~1.28, 1.29]{Ott97}, whose equivalence on finite structures is $\FO^k$-equivalence~\cite[Cor.~2.3]{Ott97}, in the form with parameters counted at each occurrence; we prove it in Appendix~\ref{app:inv}.

\subsection{Distances in definable subgraphs}
Let $\mu(w)$ be an $\FP$ formula with a distinguished free variable $w$; in a graph $G$ with values for the other free variables of $\mu$ it defines the induced subgraph $K=G[\{w:\mu(w)\}]$. Let $s,t$ be variables and let $Q$ be a set of variables containing $s$, $t$ and the free variables of $\mu$ other than $w$. Below, $\Reach$ says that $y$ is reachable from $s$ in $K$, $\Le$ that $y$ is at most as far from $s$ as $y'$, $\Int$ that $z$ lies on a shortest $s$--$t$ path, and $\Ev$ that $y$ is at even distance from $s$. We write $\mu(v)$ for $\mu$ with $w$ replaced by $v$, and define, with new bound variables,
\begin{align*}
\Reach^\mu_s(y)&:=[\ifp_{R,y}\,(y=s\wedge\mu(s))\vee(\mu(y)\wedge\exists w(E(w,y)\wedge R(w)))](y),\\
\Le^\mu_s(y,y')&:=[\ifp_{R,(y,y')}\,\Reach^\mu_s(y)\wedge\Reach^\mu_s(y')\wedge(y=s\vee(y'\ne s\wedge\exists w(E(w,y)\wedge\Reach^\mu_s(w)\\
&\qquad\wedge\forall w'((E(w',y')\wedge\mu(w'))\rightarrow R(w,w')))))](y,y'),\\
\Int^\mu_{s,t}(z)&:=[\ifp_{R,z}\,(z=t\wedge\Reach^\mu_s(t))\vee\exists z'(E(z,z')\wedge R(z')\wedge\Reach^\mu_s(z)\wedge\neg\Le^\mu_s(z',z))](z),\\
\Ev^\mu_s(y)&:=[\ifp_{R,y}\,(y=s\wedge\mu(s))\vee\exists w(E(y,w)\wedge\Reach^\mu_s(y)\wedge\Reach^\mu_s(w)\wedge\neg\Le^\mu_s(y,w)\\
&\qquad\wedge\exists w'(E(w,w')\wedge\neg\Le^\mu_s(w,w')\wedge R(w')))](y).
\end{align*}

\begin{lemma}\label{lem:dist}
In every finite graph, for all values of the variables:
\begin{enumerate}[(a)]
\item $\Reach^\mu_s(y)$ holds if and only if $s,y\in V(K)$ and $d_K(s,y)<\infty$;
\item $\Le^\mu_s(y,y')$ holds if and only if $\Reach^\mu_s(y)$, $\Reach^\mu_s(y')$ and $d_K(s,y)\le d_K(s,y')$;
\item $\Int^\mu_{s,t}(z)$ holds if and only if $z\in I_K(s,t)$;
\item $\Ev^\mu_s(y)$ holds if and only if $\Reach^\mu_s(y)$ and $d_K(s,y)$ is even;
\item all parameters of the fixed points displayed above lie in $Q$, and every occurrence of a subformula of these four formulas that does not lie inside a copy of $\mu$ has at most three free variables outside $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $d=d_K(s,\cdot)$. (a) The stages collect the vertices of $K$ at distance $0,1,2,\dots$ from $s$ in $K$. (b) The relation $R$ occurs positively in the body, so the fixed point is the least relation closed under the rule ``$y,y'$ are reachable, and $y=s$, or $y'\ne s$ and some reachable neighbor $w$ of $y$ satisfies $R(w,w')$ for every neighbor $w'$ of $y'$ in $K$''. The relation $\{(y,y'):d(y)\le d(y')<\infty\}$ is closed under the rule: if $y\ne s$ then $y'\ne s$ is reachable and has a neighbor $w'$ in $K$ with $d(w')=d(y')-1$, so $d(y)\le d(w)+1\le d(w')+1=d(y')$. Conversely every pair with $d(y)\le d(y')<\infty$ is derived, by induction on $d(y)$: if $d(y)\ge1$, take a neighbor $w$ of $y$ in $K$ with $d(w)=d(y)-1$; every neighbor $w'$ of $y'$ in $K$ is reachable with $d(w')\ge d(y')-1\ge d(w)$, so $(w,w')$ is derived by the induction hypothesis. (c) A vertex $z\ne t$ lies on a shortest $s$--$t$ path of $K$ if and only if it has a neighbor $z'$ in $K$ on such a path with $d(z')=d(z)+1$; for reachable adjacent $z,z'$, $\neg\Le^\mu_s(z',z)$ says $d(z')>d(z)$, that is $d(z')=d(z)+1$, and $R(z')$ makes $z'$ reachable. (d) A vertex $y\ne s$ is at even distance if and only if there are $w,w'$ in $K$ with $y\sim w\sim w'$, $d(y)=d(w)+1$, $d(w)=d(w')+1$ and $d(w')$ even; the conjuncts $\Reach^\mu_s(y)$, $\Reach^\mu_s(w)$ make the two negated comparisons mean exactly this, since $w'$ is reachable by $R(w')$. (e) The free variables of the four bodies outside $Q$ are the argument variables. The occurrences outside copies of $\mu$ with most free variables outside $Q$ are $E(w,y)\wedge\Reach^\mu_s(w)\wedge\forall w'(\dots)$, with $w,y,y'$, and $(E(w',y')\wedge\mu(w'))\rightarrow R(w,w')$, with $w,w',y'$, in the body of $\Le$; all others have at most two.
\end{proof}

\section{All shortest paths at once}\label{sec:allpaths}

\begin{lemma}\label{lem:allpaths}
Let $K_1,\dots,K_r$ be induced subgraphs of a graph $G$ and $s_j,t_j\in V(K_j)$ with $d_{K_j}(s_j,t_j)<\infty$. Let $\cP_j$ be the set of shortest $s_j$--$t_j$ paths of $K_j$ and $I_j=I_{K_j}(s_j,t_j)$. Let $A_j\subseteq V(G)$ for each $j$, and $B_{jj'}\subseteq V(G)^2$ for each pair $j\ne j'$. Then the following are equivalent:
\begin{enumerate}[(i)]
\item for every $(P_1,\dots,P_r)\in\cP_1\times\dots\times\cP_r$: $V(P_j)\subseteq A_j$ for all $j$, and $(z,z')\in B_{jj'}$ for all $j\ne j'$, $z\in V(P_j)$, $z'\in V(P_{j'})$;
\item $I_j\subseteq A_j$ for all $j$, and $(z,z')\in B_{jj'}$ for all $j\ne j'$, $z\in I_j$, $z'\in I_{j'}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(ii)$\Rightarrow$(i) since $V(P_j)\subseteq I_j$. (i)$\Rightarrow$(ii): the families are non-empty, so every $z\in I_j$ lies on a member of some tuple; and for $j\ne j'$, $z\in I_j$, $z'\in I_{j'}$, there are $P_j\in\cP_j$ through $z$ and $P_{j'}\in\cP_{j'}$ through $z'$, which extend to a tuple since the paths are chosen independently.
\end{proof}

The sets $A_j$, $B_{jj'}$ may depend on the positions $d_{K_j}(s_j,z)$, which are determined by $z$. The lemma does not extend to a condition on two vertices of the same path: two vertices of $I_j$ need not lie on a common shortest path (in a $4$-cycle $s$-$a$-$t$-$b$, $a,b\in I(s,t)$).

\begin{definition}\label{def:scheme}
A \emph{scheme} is a finite set of \emph{branches}. A branch consists of a tuple $\bar x$ of variables; an $\FP$ formula $\gamma(\bar x)$; a number $p\ge0$ of \emph{path requests}, the $j$-th being an $\FP$ formula $\mu_j(w,\bar x)$ and two variables $s_j,t_j$ of $\bar x$; and $\FP$ formulas $\alpha_j(\bar x,z)$ for each $j$ and $\beta_{jj'}(\bar x,z,z')$ for each $j\ne j'$. In a graph $G$ with a tuple $\bar a$ for $\bar x$, let $K_j=G[\{w:\mu_j(w,\bar a)\}]$ and let $\cP_j$ be the set of shortest $s_j$--$t_j$ paths of $K_j$. The tuple $\bar a$ is \emph{admissible} if $G\models\gamma(\bar a)$ and every $\cP_j$ is non-empty. A tuple of \emph{picks} $(P_1,\dots,P_p)\in\cP_1\times\dots\times\cP_p$ is \emph{accepted} if $\alpha_j(\bar a,z)$ holds for all $j$ and $z\in V(P_j)$, and $\beta_{jj'}(\bar a,z,z')$ holds for all $j\ne j'$, $z\in V(P_j)$, $z'\in V(P_{j'})$.
\end{definition}

A formula $\mu_j$ may use intervals of other requests, which are unions over all picks; it may not depend on a pick.

\begin{theorem}\label{thm:scheme}
Let $\mathcal{G}$ be a class of finite graphs and $\Sigma$ a scheme such that
\begin{enumerate}[(S)]
\item[\textup{(S)}] for every finite graph $G$, every branch and every admissible tuple: if some tuple of picks is accepted, then $G\in\mathcal{G}$;
\item[\textup{(C)}] for every $G\in\mathcal{G}$ there are a branch and an admissible tuple for which every tuple of picks is accepted.
\end{enumerate}
Then the $\FP$ sentence
\begin{align*}
\varphi_\Sigma:=\bigvee_{\text{branches}}\exists\bar x\Bigl[&\gamma\wedge\bigwedge_j\Reach^{\mu_j}_{s_j}(t_j)\wedge\bigwedge_j\forall z\bigl(\Int^{\mu_j}_{s_j,t_j}(z)\rightarrow\alpha_j\bigr)\\
&\wedge\bigwedge_{j\ne j'}\forall z\forall z'\bigl(\Int^{\mu_j}_{s_j,t_j}(z)\wedge\Int^{\mu_{j'}}_{s_{j'},t_{j'}}(z')\rightarrow\beta_{jj'}\bigr)\Bigr]
\end{align*}
holds in a finite graph $G$ if and only if $G\in\mathcal{G}$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:dist}, the first two conjuncts say that $\bar x$ is admissible, and by Lemmas~\ref{lem:dist}(c) and~\ref{lem:allpaths} the others say, for an admissible tuple, that every tuple of picks is accepted. If $G\models\varphi_\Sigma$, the witnessing tuple is admissible, its families are non-empty, so some tuple of picks exists and is accepted, and $G\in\mathcal{G}$ by (S). If $G\in\mathcal{G}$, the branch and tuple of (C) witness $\varphi_\Sigma$.
\end{proof}

Published correctness proofs give (C) in one of two ways.

\begin{lemma}[Exchange]\label{lem:exchange}
Fix a graph, a branch and an admissible tuple. Let $\cW$ be a non-empty set, and for each $W\in\cW$ let $(P_1(W),\dots,P_p(W))\in\cP_1\times\dots\times\cP_p$ be an accepted tuple of picks. Suppose that for every $W\in\cW$, every $j$ and every $Q\in\cP_j$ there is $W'\in\cW$ with $P_j(W')=Q$ and $P_i(W')=P_i(W)$ for $i\ne j$. Then every tuple of picks is accepted.
\end{lemma}
\begin{proof}
Given $(Q_1,\dots,Q_p)$, start from any $W_0\in\cW$ and for $j=1,\dots,p$ choose $W_j$ with $P_j(W_j)=Q_j$ and $P_i(W_j)=P_i(W_{j-1})$ for $i\ne j$. Then $W_p$ has the tuple $(Q_1,\dots,Q_p)$, which is accepted.
\end{proof}

\begin{lemma}[Union]\label{lem:union}
Let $\cP$ be a set of paths of a graph $G$ with union $I$, let $D(z)\subseteq V(G)$ for each vertex $z$, and put $X(P)=\bigcup_{z\in V(P)}D(z)$ and $X^{\cup}=\bigcup_{P\in\cP}X(P)=\bigcup_{z\in I}D(z)$. Let $C$ be a subgraph of $G$ and $\mathfrak{M}$ a set of subsets of $V(G)$. If $X(P)\cap V(C)=\emptyset$ for every $P\in\cP$, and for some $P_0\in\cP$ every member of $\mathfrak{M}$ meets $X(P_0)$, then $X^{\cup}\cap V(C)=\emptyset$ and every member of $\mathfrak{M}$ meets $X^{\cup}$.
\end{lemma}
\begin{proof}
$X^{\cup}$ is a union of sets disjoint from $V(C)$, and it contains $X(P_0)$.
\end{proof}

Here $C$ is the hole to be kept, $\mathfrak{M}$ a set of configurations to be destroyed (the vertices that are major for $C$, the vertex sets of certain shortcuts across $C$), and $X(P)$ the set that an algorithm deletes after picking $P$. The lemma replaces the pick by all picks whenever the published proof shows $X(P)\cap V(C)=\emptyset$ for every pick; it applies to configurations whose definition refers only to their own vertices and to $C$, so that they are the same in $G$ and in $G-X$.

\section{Odd holes}\label{sec:odd}

\subsection{Published facts}
Following~\cite[Sect.~2]{CLSSV05}, a \emph{pyramid} in $G$ is an induced subgraph formed by a triangle $\{b_1,b_2,b_3\}$, a fourth vertex $a$ (the \emph{apex}) and three paths $P_1,P_2,P_3$ such that $P_i$ is between $a$ and $b_i$; for $i\ne j$, $a$ is the only vertex in both $P_i$ and $P_j$, and $b_ib_j$ is the only edge between $V(P_i)\setminus\{a\}$ and $V(P_j)\setminus\{a\}$; and $a$ is adjacent to at most one of $b_1,b_2,b_3$. Two of the three paths have lengths of the same parity; they have total length at least $3$, hence at least $4$, and with the edge between their ends in the triangle they form an odd hole. A pyramid is \emph{optimal} if no pyramid of $G$ has fewer vertices. Its \emph{frame} is the tuple $(a,b_1,b_2,b_3,\allowbreak s_1,s_2,s_3,\allowbreak m_1,m_2,m_3)$ in which $s_i$ is the neighbor of $a$ in $P_i$ and $m_i\in V(P_i)$ satisfies $d_{P_i}(a,m_i)-d_{P_i}(m_i,b_i)\in\{0,1\}$.

\begin{fact}[{\cite[2.1]{CLSSV05}}]\label{fact:pyr}
Let $K$ be an optimal pyramid with frame $(a,b_1,b_2,b_3,\allowbreak s_1,s_2,s_3,\allowbreak m_1,m_2,m_3)$, let $S_1,T_1$ be the subpaths of $P_1$ from $m_1$ to $s_1$ and to $b_1$, and let $F$ be the set of vertices non-adjacent to each of $s_2,s_3,b_2,b_3$. If $Q$ is a path between $s_1$ and $m_1$ with interior in $F$, of minimum length over all such paths, then $a$-$s_1$-$Q$-$m_1$-$T_1$-$b_1$ is a path $P_1'$, and $P_1',P_2,P_3$ form an optimal pyramid. If $Q$ is a path between $m_1$ and $b_1$ with interior in $F$, of minimum length over all such paths, then $a$-$s_1$-$S_1$-$m_1$-$Q$-$b_1$ is a path $P_1'$, and $P_1',P_2,P_3$ form an optimal pyramid. Likewise for $P_2$ and $P_3$.
\end{fact}

A \emph{jewel} in $G$ is a sequence $v_1,\dots,v_5,P$ of distinct vertices $v_1,\dots,v_5$ with $v_1v_2$, $v_2v_3$, $v_3v_4$, $v_4v_5$, $v_5v_1$ edges and $v_1v_3$, $v_2v_4$, $v_1v_4$ non-edges, and a path $P$ between $v_1$ and $v_4$ such that $v_2,v_3,v_5$ have no neighbors in the interior of $P$. A graph with a jewel has an odd hole~\cite[3.2]{CLSSV05}.

Let $C$ be a shortest odd hole of $G$. A vertex $v\notin V(C)$ is \emph{$C$-major} if the set of its neighbors in $C$ is not contained in a $3$-vertex path of $C$, and $C$ is \emph{clean} (in $G$) if no vertex of $G$ is $C$-major.

\begin{fact}[{\cite[4.1]{CLSSV05}}]\label{fact:sp}
Let $G$ be a graph containing no jewel or pyramid, and let $C$ be a clean shortest odd hole in $G$. Let $u,v\in V(C)$ be distinct and non-adjacent, and let $L_1,L_2$ be the two subpaths of $C$ joining $u,v$, where $\len{L_1}<\len{L_2}$. Then $L_1$ is a shortest path in $G$ between $u$ and $v$, and for every shortest path $P$ in $G$ between $u$ and $v$, $P\cup L_2$ is a shortest odd hole in $G$, and it is clean.
\end{fact}

Following~\cite[Sect.~2]{CSSS20}, a shortest odd hole $C$ is \emph{heavy-cleanable} if some edge $uv$ of $C$ is such that every $C$-major vertex is adjacent to $u$ or $v$, and $G$ is a \emph{candidate} if it has no jewel, no pyramid and no heavy-cleanable shortest odd hole (so no $5$-hole). For $x\notin V(C)$, an \emph{$x$-gap}~\cite[Sect.~4]{CSSS20} is a path of $C$ of length at least two whose ends are adjacent to $x$ and whose internal vertices are not.

\begin{fact}[{\cite[Sect.~4, proof of correctness of the preliminary algorithm]{CSSS20}}]\label{fact:cand}
Let $G$ be a candidate and $C$ a shortest odd hole of $G$. Then there are a $C$-major vertex $x$, an $x$-gap $D$ of even length at least $4$ with ends $d_1,d_2$, such that the other path of $C$ between $d_1$ and $d_2$ has length at least $3$, and an edge $c_2c_3$ of $C$, such that every $C$-major vertex other than $x$ is adjacent to both $d_1$ and $d_2$ or has a neighbor in the interior of $D$, and every $C$-major vertex non-adjacent to $x$ is adjacent to $c_2$ or $c_3$.
\end{fact}

\subsection{Pyramids}
Fact~\ref{fact:pyr} replaces one half of a path of an optimal pyramid at a time; so the test guesses a frame and asks for every choice of the six halves. For vertices $b_1,b_2,b_3,s_1,s_2,s_3,m_1,m_2,m_3$ and $\{i,j,k\}=\{1,2,3\}$ let $F_i$ be the set of vertices other than $s_j,s_k,b_j,b_k$ that are non-adjacent to each of them; let $\cS_i$ be the set of shortest $s_i$--$m_i$ paths of $G[F_i\cup\{s_i,m_i\}]$ and $\cT_i$ the set of shortest $m_i$--$b_i$ paths of $G[F_i\cup\{m_i,b_i\}]$. Let $\mathrm{PYR}$ be the statement that there are $b_1,b_2,b_3,s_1,s_2,s_3,m_1,m_2,m_3$ and $a$ with:
\begin{enumerate}[(P1)]
\item for $i\ne j$, $\{b_i,s_i\}\cap\{b_j,s_j\}=\emptyset$ and $b_ib_j$ is the only edge between these two sets;
\item $a$ is adjacent to $s_1,s_2,s_3$ and to at most one of $b_1,b_2,b_3$, and if $a$ is adjacent to $b_i$ then $s_i=b_i$;
\item the six sets $\cS_i,\cT_i$ are non-empty;
\item for every choice of $S_i\in\cS_i$, $T_i\in\cT_i$ ($i=1,2,3$): $V(S_i)\cap V(T_i)=\{m_i\}$ and no edge joins $V(S_i)\setminus\{m_i\}$ to $V(T_i)\setminus\{m_i\}$; and for $i\ne j$, $V(S_i\cup T_i)$ and $V(S_j\cup T_j)$ are disjoint and $b_ib_j$ is the only edge between them.
\end{enumerate}
Condition (P4) relates vertices of two different families only, so by Lemma~\ref{lem:allpaths} it is equivalent to the same condition on the six intervals.

\begin{lemma}\label{lem:pyr}
For every finite graph $G$, $\mathrm{PYR}$ holds in $G$ if and only if $G$ has a pyramid.
\end{lemma}
\begin{proof}
\emph{Soundness.} Let the vertices satisfy (P1)--(P4) and choose $S_i,T_i$, which is possible by (P3). The paths $S_i,T_i$ are induced, so by (P4) $P_i:=S_i\cup T_i$ is an induced path from $s_i$ to $b_i$; the three paths are pairwise disjoint and the only edges between them are those of the triangle $\{b_1,b_2,b_3\}$ (a triangle by (P1)). We show $a\notin V(P_i)$. The interiors of $S_i,T_i$ lie in $F_i$, and $a\notin F_i$ since $a$ is adjacent to $s_j$; $a\ne s_i$ since $a$ is adjacent to $s_i$; $a\ne b_i$ since $b_i$ is adjacent to two of $b_1,b_2,b_3$; and $a\ne m_i$, since otherwise $a\in V(P_i)$ and the edge $as_j$, which is not an edge of the triangle, joins $P_i$ to $P_j$. For each $i$ let $n_i$ be the neighbor of $a$ on $P_i$ closest to $b_i$ along $P_i$ (one exists: $s_i$), and let $R_i$ consist of $a$ and the subpath of $P_i$ from $n_i$ to $b_i$. Then $R_1,R_2,R_3$ are induced paths from $a$ to $b_1,b_2,b_3$ that pairwise share only $a$, the only edges between $V(R_i)\setminus\{a\}$ and $V(R_j)\setminus\{a\}$ are $b_ib_j$, and $a$ is adjacent to at most one $b_i$ by (P2). So $G$ has a pyramid.

\emph{Completeness.} Let $K$ be an optimal pyramid of $G$, formed by $P_1,P_2,P_3$, with frame $(a,b_1,b_2,b_3,\allowbreak s_1,s_2,s_3,\allowbreak m_1,m_2,m_3)$. Then (P1) and (P2) hold by the definition of a pyramid (if $a$ is adjacent to $b_i$ then $P_i$, being induced, is the edge $ab_i$). Let $S_i^K,T_i^K$ be the subpaths of $P_i$ from $s_i$ to $m_i$ and from $m_i$ to $b_i$. Their interiors avoid $s_j,s_k,b_j,b_k$ and have no neighbors among them, so they lie in $F_i$. Let $\lambda$ be the minimum length of a path between $s_1$ and $m_1$ with interior in the set $F$ of Fact~\ref{fact:pyr}. By Fact~\ref{fact:pyr} a path $Q$ attaining $\lambda$ gives an optimal pyramid, which has as many vertices as $K$, so $\lambda=\len{S_1^K}$. As $F_1\subseteq F$ and $S_1^K$ has interior in $F_1$, every member of $\cS_1$ has length $\lambda$ and is a path of minimum length with interior in $F$. The same holds for $\cT_1$ and for $i=2,3$; in particular (P3) holds. Now let $S_i\in\cS_i$, $T_i\in\cT_i$ be arbitrary. Replace $S_1^K$ by $S_1$: by Fact~\ref{fact:pyr} the result is an optimal pyramid, and it has the same frame, since $s_1$ is still the neighbor of $a$ and the two parts of the path at $m_1$ keep their lengths. The sets $F$, $F_i$ depend only on the frame, so the argument applies again; after six replacements, $a$-$s_i$-$S_i$-$m_i$-$T_i$-$b_i$ ($i=1,2,3$) form a pyramid, so (P4) holds.
\end{proof}

\subsection{Clean holes}
For an induced subgraph $H$ of $G$ let $\mathrm{CLEAN}(H)$ be the statement that there are $u_1,u_2,u_3\in V(H)$, pairwise distinct, pairwise non-adjacent and pairwise at finite distance in $H$, such that $d_H(u_1,u_2)+d_H(u_2,u_3)+d_H(u_3,u_1)$ is odd and, for every choice of shortest paths $P_{12},P_{23},P_{31}$ of $H$ ($P_{ab}$ between $u_a$ and $u_b$), any two of the three paths meet exactly in their common end $u$ and no edge joins their vertex sets with $u$ removed. For $L\ge1$ let $\mathrm{CLEAN}_{\ge L}(H)$ be the same statement with the additional condition that the sum of the three distances is at least $L$.

\begin{lemma}\label{lem:clean}
Let $H$ be a graph.
\begin{enumerate}[(a)]
\item If $u_1,u_2,u_3$ witness $\mathrm{CLEAN}(H)$, then for every choice of the three shortest paths their union is an odd hole of $H$ of length $d_H(u_1,u_2)+d_H(u_2,u_3)+d_H(u_3,u_1)\ge7$.
\item Let $\cC$ be a non-empty set of holes of $H$, all of the same odd length $2n+1\ge7$, such that for every $C\in\cC$ and all distinct non-adjacent $u,v\in V(C)$, with $L_1,L_2$ the subpaths of $C$ joining them and $\len{L_1}<\len{L_2}$: $L_1$ is a shortest $u$--$v$ path of $H$, and $P\cup L_2\in\cC$ for every shortest $u$--$v$ path $P$ of $H$. Then $\mathrm{CLEAN}_{\ge 2n+1}(H)$ holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The three paths are induced, each two meet exactly in a common end, and an edge between two of them is incident with their common end $u$, hence is an edge of the path containing its other end, since that path is induced and contains $u$. So the union is an induced cycle; its length is the sum of the three distances, each at least $2$, and is odd, hence at least $7$.

(b) Let $C\in\cC$ and choose $u_1,u_2,u_3\in V(C)$ cutting $C$ into three paths of lengths $n$, $\lceil(n+1)/2\rceil$, $\lfloor(n+1)/2\rfloor$; as $n\ge3$ these lie between $2$ and $n$. The $u_a$ are distinct and pairwise non-adjacent, and each of the three paths is the shorter of the two subpaths of $C$ joining its ends, since the other has length at least $n+1$. By the hypothesis the three distances in $H$ are these lengths, with odd sum $2n+1$. Let $P_{12},P_{23},P_{31}$ be arbitrary shortest paths. By the hypothesis, replacing the subpath of $C$ between $u_1$ and $u_2$ by $P_{12}$ gives a member $C'$ of $\cC$; it has $2n+1$ vertices and contains $u_3$, and its three subpaths between the $u_a$ have the same lengths as before. Applying the hypothesis to $C'$ and $u_2,u_3$, and then to the result and $u_3,u_1$, we get that $P_{12}\cup P_{23}\cup P_{31}$ is a hole with $2n+1$ vertices. As the three lengths sum to $2n+1$, any two of the paths meet exactly in their common end $u$. As the hole is induced, an edge joining two of the paths with $u$ removed would be an edge of the hole, hence an edge of one of these two paths (impossible, as that path would then contain both ends of the edge and $u$, and is induced) or of the third path, joining the two ends other than $u$, which are non-adjacent.
\end{proof}

\subsection{The cleaning tuples}
For an induced path $c_1$-$c_2$-$c_3$-$c_4$ of $G$ let $X(\bar c)$ be the set of vertices other than $c_1,\dots,c_4$ adjacent to $c_2$ or $c_3$, and let $\mathrm{HEAVY}$ be the statement that $\mathrm{CLEAN}(G-X(\bar c))$ holds for some induced path $c_1$-$c_2$-$c_3$-$c_4$. In the $8$-tuple below, $x$, $d_1,d_2$ and the edge $c_2c_3$ are those of Fact~\ref{fact:cand} and $d_3$ is the middle vertex of the gap; the deletions keep $C$ and remove every $C$-major vertex (Lemma~\ref{lem:tuple}). For an $8$-tuple $\tau=(c_1,c_2,c_3,c_4,d_1,x,d_2,d_3)$, define as in~\cite[Sect.~4]{CSSS20}: $X_1$, the set of vertices other than $x$ adjacent to both $d_1$ and $d_2$; $X_2=X(\bar c)$; $G'=G-(X_1\cup X_2)$; $Y$, the set of vertices of $G'$ different from and non-adjacent to $x$; $K=G[Y\cup\{d_1,d_2\}]$; $F_i=I_K(d_3,d_i)\cap Y$ for $i=1,2$; $X_3$, the set of vertices of $G'$ other than $d_1,d_2,d_3,x$ that are not in $F_1\cup F_2$ and have a neighbor in $F_1\cup F_2\cup\{d_3\}$; and $H_\tau=G-(X_1\cup X_2\cup X_3\cup\{x\})$. Let $\mathrm{CAND}$ be the statement that for some $8$-tuple $\tau$ such that $c_1$-$c_2$-$c_3$-$c_4$ and $d_1$-$x$-$d_2$ are induced paths, $d_3\in Y$ and $d_K(d_3,d_1)=d_K(d_3,d_2)<\infty$, the statement $\mathrm{CLEAN}(H_\tau)$ holds. The set $X_3$ is defined from all shortest paths at once; no path is picked.

\begin{lemma}\label{lem:tuple}
For every candidate $G$ and every shortest odd hole $C$ of $G$ there is an $8$-tuple $\tau$ such that $c_1$-$c_2$-$c_3$-$c_4$ and $d_1$-$x$-$d_2$ are induced paths, $d_3\in Y$, $d_K(d_3,d_1)=d_K(d_3,d_2)<\infty$, and $C$ is a clean shortest odd hole of $H_\tau$.
\end{lemma}
This is the correctness statement of the preliminary algorithm of~\cite[Sect.~4]{CSSS20}. Its proof there applies Fact~\ref{fact:sp} to paths with interior in $Y$; we write the proof out in Appendix~\ref{app:tuple}, applying Fact~\ref{fact:sp} in the graph $G[Y\cup V(C)]$, in which $C$ is clean.

\subsection{Proof of Theorem~\ref{thm:main}(a) and (b)}
Let $\mathrm{C5}$ say that $G$ has an induced $5$-cycle, and let $\mathrm{JEWEL}$ say that there are distinct $v_1,\dots,v_5$ with $v_1v_2,v_2v_3,v_3v_4,v_4v_5,v_5v_1$ edges and $v_1v_3,v_2v_4,v_1v_4$ non-edges such that $v_1$ and $v_4$ are joined by a path of $G[F\cup\{v_1,v_4\}]$, where $F$ is the set of vertices other than $v_1,\dots,v_5$ non-adjacent to each of $v_2,v_3,v_5$. Put
\[\varphi_{\mathrm{OH}}:=\mathrm{C5}\vee\mathrm{JEWEL}\vee\mathrm{PYR}\vee\mathrm{HEAVY}\vee\mathrm{CAND}\]
(a $5$-hole; a jewel; a pyramid; a clean odd hole after deleting the neighbors of one edge; the same after the deletions of an $8$-tuple). Each disjunct is expressed by an $\FP$ formula: the sets $F$, $F_i$, $X(\bar c)$, $X_1$, $X_2$, $Y$ are first-order definable from the guessed vertices; reachability, distance comparison, parity of a distance and intervals in subgraphs defined by $\FP$ formulas are $\FP$-definable by Lemma~\ref{lem:dist} ($d_K(d_3,d_1)=d_K(d_3,d_2)<\infty$ is $\Le_{d_3}(d_1,d_2)\wedge\Le_{d_3}(d_2,d_1)$); and the conditions on every choice of shortest paths in $\mathrm{PYR}$ and $\mathrm{CLEAN}$ relate vertices of two different families, so they are first-order conditions on intervals by Lemma~\ref{lem:allpaths}. The formulas are written out in Appendix~\ref{app:width}.

\emph{Soundness.} A $5$-hole is an odd hole. If $\mathrm{JEWEL}$ holds, a shortest path between $v_1$ and $v_4$ in $G[F\cup\{v_1,v_4\}]$ is a path $P$ of $G$ with $v_2,v_3,v_5$ having no neighbors in its interior, so $G$ has a jewel and hence an odd hole. If $\mathrm{PYR}$ holds, $G$ has a pyramid (Lemma~\ref{lem:pyr}), hence an odd hole. If $\mathrm{HEAVY}$ or $\mathrm{CAND}$ holds, an induced subgraph of $G$ has an odd hole by Lemma~\ref{lem:clean}(a).

\emph{Completeness.} Let $G$ have an odd hole. If $G$ has a $5$-hole or a pyramid, $\mathrm{C5}$ or $\mathrm{PYR}$ holds. If $G$ has a jewel $v_1,\dots,v_5,P$: the interior of $P$ contains neither $v_2$ nor $v_3$ (each is adjacent to the other); if it contains $v_5$, then $P$, being induced, is $v_1$-$v_5$-$v_4$, so $v_5$ is non-adjacent to $v_2,v_3$ and $v_1,\dots,v_5$ induce a $5$-hole; otherwise the interior of $P$ lies in $F$ and $\mathrm{JEWEL}$ holds. So assume $G$ has no $5$-hole, jewel or pyramid; then neither has any induced subgraph of $G$, and a shortest odd hole has length at least $7$.

Case 1: some shortest odd hole $C$ is heavy-cleanable, with edge $c_2c_3$. Let $c_1$-$c_2$-$c_3$-$c_4$ be a path of $C$. Then $X(\bar c)$ contains no vertex of $C$ (whose vertices adjacent to $c_2$ or $c_3$ are $c_1,\dots,c_4$, as $C$ has length at least $7$) and contains every $C$-major vertex, so $C$ is a clean shortest odd hole of $H=G-X(\bar c)$. Let $\cC$ be the set of clean shortest odd holes of $H$; by Fact~\ref{fact:sp} it satisfies the hypothesis of Lemma~\ref{lem:clean}(b), so $\mathrm{CLEAN}(H)$ and $\mathrm{HEAVY}$ hold.

Case 2: no shortest odd hole is heavy-cleanable. Then $G$ is a candidate; let $C$ be a shortest odd hole and $\tau$ the tuple of Lemma~\ref{lem:tuple}. As in Case 1, with $H_\tau$ in place of $H$, $\mathrm{CLEAN}(H_\tau)$ holds, and so does $\mathrm{CAND}$. This proves (a).

(b) The complement of $G$ satisfies an $\FP$ sentence $\varphi$ if and only if $G$ satisfies the sentence obtained by replacing every atom $E(x,y)$ by $x\ne y\wedge\neg E(x,y)$. So by (a), $G\not\models\varphi_{\mathrm{OH}}$ and $G\not\models\overline{\varphi}_{\mathrm{OH}}$ if and only if neither $G$ nor its complement has an odd hole, which by the strong perfect graph theorem~\cite{CRST06} holds if and only if $G$ is perfect.

Part (c) is proved in Appendix~\ref{app:width} from Lemmas~\ref{lem:dist}(e) and~\ref{lem:inv}. In the language of Section~\ref{sec:allpaths}, $\varphi_{\mathrm{OH}}$ is the sentence of a scheme with five branches; (S) is the soundness part above, and (C) is obtained from Facts~\ref{fact:pyr} and~\ref{fact:sp} by Lemma~\ref{lem:exchange}, with the optimal pyramids of a given frame and the clean shortest odd holes through $u_1,u_2,u_3$ as the sets $\cW$.

\subsection{A lower bound on the number of variables}
\begin{proposition}\label{prop:lower}
Let $R$ be the $4\times4$ rook's graph: the graph on $\mathbb{Z}_4\times\mathbb{Z}_4$ in which two distinct vertices are adjacent if they agree in a coordinate, and $S$ the graph on $\mathbb{Z}_4\times\mathbb{Z}_4$ in which $u,v$ are adjacent if $v-u\in\{\pm(1,0),\pm(0,1),\pm(1,1)\}$ (the Shrikhande graph). Then $R$ and $S$ satisfy the same sentences of $C^3$, $R$ is perfect, and $S$ has a $5$-hole.
\end{proposition}
\begin{proof}
Both graphs are regular of degree $6$ on $16$ vertices, any two adjacent vertices have exactly $2$ common neighbors, and any two non-adjacent vertices have exactly $2$ common neighbors; for $S$ this is checked at the differences $(1,0),(0,1),(1,1)$ and $(2,0),(0,2),(2,2),(1,2),(2,1),(1,3)$, which represent all cases up to the automorphisms $v\mapsto-v$ and $(i,j)\mapsto(j,i)$. Hence, in either graph, for vertices $a,b$ the number of vertices $w$ with prescribed relations (equal, adjacent, non-adjacent) to $a$ and to $b$ depends only on the relation between $a$ and $b$, and is the same in both graphs. In the $3$-pebble counting game~\cite[Sect.~2.1]{Ott97}, started with all pebbles on one vertex in each graph, Player II can therefore keep the pebbled map a partial isomorphism forever: when a pebble is lifted and the other two lie on $(a,b)$ and $(a',b')$, there is a bijection between the vertex sets that preserves the relations to $(a,b)$ and $(a',b')$, and Player II answers along it. By~\cite[Thm.~2.2]{Ott97}, $R$ and $S$ satisfy the same sentences of $C^3$.

In $R$, three pairwise adjacent vertices agree in one and the same coordinate. In a hole of $R$ two consecutive edges cannot both join vertices agreeing in the first coordinate (their three vertices would be pairwise adjacent), and likewise for the second; so the two kinds of edges alternate and the hole is even. If the complement of $R$ had an induced cycle $w_0,\dots,w_{n-1}$ with $n\ge7$, then $w_0,w_2,w_4$ and $w_0,w_2,w_5$ would be triangles of $R$, so $w_4,w_5$ would agree with $w_0,w_2$ in the same coordinate and be adjacent in $R$, which they are not; and a $5$-hole of the complement is a $5$-hole of $R$. So neither $R$ nor its complement has an odd hole, and $R$ is perfect by~\cite{CRST06}. In $S$, the vertices $(0,0),(0,1),(0,2),(1,3),(1,0)$ induce a $5$-cycle in this order: the five consecutive differences are $(0,1),(0,1),(1,1),(0,1),(-1,0)$, and the other five differences $(0,2),(1,3),(1,2),(1,3),(1,2)$ are not in the connection set.
\end{proof}

\appendix

\section{Proof of Lemma~\ref{lem:inv}}\label{app:inv}

The argument is the usual comparison of the $\FO^k$-types of tuples, (I1)--(I6) below, carried through the fixed points: each fixed-point relation is indexed by the values of its parameters, and agreement on related tuples is kept from stage to stage. We read $\forall y\,\theta$ as $\neg\exists y\,\neg\theta$ and $\theta\rightarrow\theta'$ as $\neg\theta\vee\theta'$; this does not change the width. Let $k\ge1$, and let $G,H$ be finite graphs that satisfy the same sentences of $\FO^k$. For $m\le k$, $\bar a\in V(G)^m$ and $\bar b\in V(H)^m$ write $\bar a\sim\bar b$ if $G\models\psi[\bar a]\Leftrightarrow H\models\psi[\bar b]$ for every formula $\psi$ of $\FO^k$ whose free variables are among $x_1,\dots,x_m$. For a map $\pi\colon\{1,\dots,m'\}\to\{1,\dots,m\}$ we write $\bar a\circ\pi$ for the tuple $(a_{\pi(1)},\dots,a_{\pi(m')})$.
\begin{enumerate}[label=\textup{(I\arabic*)}]
\item The empty tuples are related, by the hypothesis on $G$ and $H$.
\item If $\bar a\sim\bar b$, then $a_i=a_j\Leftrightarrow b_i=b_j$ and $a_ia_j\in E(G)\Leftrightarrow b_ib_j\in E(H)$ for all $i,j\le m$ (atomic formulas).
\item If $\bar a\sim\bar b$ and $\pi$ is injective, then $\bar a\circ\pi\sim\bar b\circ\pi$. Indeed, extend $\pi$ to a permutation $\sigma$ of $\{1,\dots,k\}$; for a formula $\psi$ with free variables among $x_1,\dots,x_{m'}$ let $\psi^\sigma$ be obtained by replacing every variable $x_i$, free or bound, by $x_{\sigma(i)}$. Then $\psi^\sigma$ is a formula of $\FO^k$ with free variables among $x_1,\dots,x_m$, and $G\models\psi[\bar a\circ\pi]\Leftrightarrow G\models\psi^\sigma[\bar a]$; the same holds in $H$.
\item If $\bar a\sim\bar b$, $m<k$ and $a\in V(G)$, then $(\bar a,a)\sim(\bar b,b)$ for some $b\in V(H)$; and symmetrically, for every $b\in V(H)$ there is such an $a\in V(G)$. Indeed, if no $b$ works, choose for every $b\in V(H)$ a formula $\psi_b$ of $\FO^k$ with free variables among $x_1,\dots,x_{m+1}$ that holds for $(\bar a,a)$ in $G$ and fails for $(\bar b,b)$ in $H$ (negate it if necessary). Then $\exists x_{m+1}\bigwedge_{b\in V(H)}\psi_b$ holds for $\bar a$ in $G$ and fails for $\bar b$ in $H$, a contradiction; the conjunction is finite because $H$ is finite.
\item If $\bar a\sim\bar b$, $m<k$ and $i\le m$, then $(\bar a,a_i)\sim(\bar b,b_i)$: by (I4) there is $b$ with $(\bar a,a_i)\sim(\bar b,b)$, and $b=b_i$ by (I2).
\item If $\bar a\sim\bar b$ and $\pi$ is any map with $m'\le k$, then $\bar a\circ\pi\sim\bar b\circ\pi$: by (I3) pass to the tuple that lists each index in the image of $\pi$ once, append the repeated entries one at a time by (I5) (the tuple has fewer than $m'\le k$ entries before each step), and reorder by (I3).
\end{enumerate}
For a set $U$ of at most $k$ variables and assignments $\alpha\colon U\to V(G)$, $\beta\colon U\to V(H)$, write $\alpha\sim\beta$ if the tuples of values along an enumeration of $U$ are related; by (I3) this does not depend on the enumeration. By (I6), if $\alpha\sim\beta$ on $U$ and $\pi\colon U'\to U$ is any map with $|U'|\le k$, then $\alpha\circ\pi\sim\beta\circ\pi$; in particular restrictions of related assignments are related.

Let $\varphi$ be a parameter-safe $\FP$ sentence of width at most $k$ in which different fixed points bind different relation variables. For a relation variable $R$, bound in $[\ifp_{R,\bar x_R}\psi_R](\bar t)$, let $W_R=P(\psi_R)$: the parameters of this fixed point and of all fixed points whose bodies contain it. The variables $\bar x_R$ are not in $W_R$, and $V(\psi_R)=W_R\cup\bar x_R$, so $|W_R\cup\bar x_R|\le k$. By parameter-safety no variable of $W_R$ is bound inside $\psi_R$; hence the values of the variables in $W_R$ are the same at every occurrence inside $\psi_R$ during the evaluation of the fixed point, and the stages of $R$ depend only on these values and on the relation variables free in the fixed point. A \emph{parametrized relation} for $R$ over $G$ assigns to every $\gamma\colon W_R\to V(G)$ a relation $\mathbf{R}^G(\gamma)$ on $V(G)$ of the arity of $R$. A pair $(\mathbf{R}^G,\mathbf{R}^H)$ is \emph{compatible} if for all assignments $\alpha$ over $G$ and $\beta$ over $H$ on $W_R\cup\bar x_R$ with $\alpha\sim\beta$: $\alpha(\bar x_R)\in\mathbf{R}^G(\alpha|_{W_R})\Leftrightarrow\beta(\bar x_R)\in\mathbf{R}^H(\beta|_{W_R})$. For an occurrence $\theta$ of a subformula of $\varphi$, every relation variable $R$ free in $\theta$ has $W_R\subseteq P(\theta)\subseteq V(\theta)$, since $\theta$ lies in $\psi_R$; for $\alpha\colon V(\theta)\to V(G)$ we evaluate $\theta$ with each such $R$ interpreted by $\mathbf{R}^G(\alpha|_{W_R})$.

\emph{Claim.} For every occurrence $\theta$, all compatible pairs for the relation variables free in $\theta$, and all $\alpha\sim\beta$ on $V(\theta)$: $\theta$ holds in $G$ under $\alpha$ if and only if it holds in $H$ under $\beta$.

The lemma is the claim for $\theta=\varphi$, where $V(\varphi)=\emptyset$ and (I1) applies. We prove the claim by induction on $\theta$.

\emph{Atoms $y=y'$, $E(y,y')$:} by (I2). \emph{Atoms $R(\bar y)$:} let $\pi$ map $W_R\cup\bar x_R$ to $V(\theta)$, as the identity on $W_R$ and sending $\bar x_R$ to $\bar y$. Then $\alpha\circ\pi\sim\beta\circ\pi$ by (I6), and compatibility gives the claim.

\emph{$\neg\theta_1$, $\theta_1\wedge\theta_2$, $\theta_1\vee\theta_2$:} $V(\theta_i)\subseteq V(\theta)$; restrict and use the induction hypothesis.

\emph{$\exists y\,\theta_1$:} here $P(\theta_1)=P(\theta)$ and $y\notin P(\theta)$ by parameter-safety, so the interpretations of the relation variables do not depend on the value of $y$, and $U:=V(\theta_1)\setminus\{y\}\subseteq V(\theta)$. If $y\in V(\theta_1)$ then $|U|<k$, and by (I4) every extension of $\alpha|_U$ by a value of $y$ is related to some extension of $\beta|_U$, and conversely; the induction hypothesis gives the claim. If $y\notin V(\theta_1)$, the formula holds in $G$ under $\alpha$ if and only if $V(G)\ne\emptyset$ and $\theta_1$ holds under $\alpha|_U$; and $V(G)\ne\emptyset\Leftrightarrow V(H)\ne\emptyset$ by (I1) and (I4).

\emph{$[\ifp_{R,\bar x}\psi](\bar t)$:} here $W_R\subseteq V(\theta)$ and $V(\psi)=W_R\cup\bar x$. Let $\mathbf{R}_0$ be empty for all $\gamma$, and let $\mathbf{R}_{i+1}(\gamma)$ be $\mathbf{R}_i(\gamma)$ together with all $\bar a$ such that $\psi$ holds under $\gamma$, $\bar x\mapsto\bar a$ with $R$ interpreted by $\mathbf{R}_i(\gamma)$; do this over $G$ and over $H$. The pair $(\mathbf{R}_0^G,\mathbf{R}_0^H)$ is compatible, and if $(\mathbf{R}_i^G,\mathbf{R}_i^H)$ is compatible then so is $(\mathbf{R}_{i+1}^G,\mathbf{R}_{i+1}^H)$, by the induction hypothesis for the occurrence $\psi$. Hence the pair of unions over all $i$ is compatible. These unions are the fixed points, so $\theta$ holds in $G$ under $\alpha$ if and only if $\alpha(\bar t)\in\bigcup_i\mathbf{R}^G_i(\alpha|_{W_R})$, and the claim follows as for atoms $R(\bar y)$, with $\bar t$ in place of $\bar y$. \qed

\section{Proof of Lemma~\ref{lem:tuple}}\label{app:tuple}

We check in turn that the guessed objects exist, that $C$ survives the deletions of $X_1$, $X_2$ and $X_3$, and that every $C$-major vertex is deleted. Let $G$ be a candidate, $C$ a shortest odd hole, and let $x$, $D$, $d_1,d_2$, $c_2c_3$ be as in Fact~\ref{fact:cand}. Let $d_3$ be the middle vertex of $D$, let $D^i$ be the subpath of $D$ between $d_3$ and $d_i$, of length $\len{D}/2\ge2$, and let $c_1$-$c_2$-$c_3$-$c_4$ be a path of $C$; it is an induced path of $G$, as $C$ has length at least $7$. Both paths of $C$ between $d_1$ and $d_2$ have length at least $3$; so $d_1$-$x$-$d_2$ is an induced path and no vertex of $C$ is adjacent to both $d_1$ and $d_2$, that is, $X_1\cap V(C)=\emptyset$. The vertices of $C$ adjacent to $c_2$ or $c_3$ are among $c_1,\dots,c_4$, so $X_2\cap V(C)=\emptyset$. Hence $V(C)\subseteq V(G')$; the interior vertices of $D$, among them $d_3$, are non-adjacent to $x$ and so belong to $Y$.

Let $y\ne x$ be a $C$-major vertex of $G'$. As $y\notin X_1$, $y$ has a neighbor in the interior of $D$; as $y\notin X_2$, $y$ is adjacent to neither $c_2$ nor $c_3$, hence adjacent to $x$ (Fact~\ref{fact:cand}). So $y\notin Y$. Consequently the graph $G''=G[Y\cup V(C)]$ has no $C$-major vertex: $C$ is a clean shortest odd hole of $G''$, and $G''$ has no jewel or pyramid. Apply Fact~\ref{fact:sp} in $G''$ to $d_3$ and $d_i$: the path $D^i$ is shorter than the other path $L^i$ of $C$ between them, so $D^i$ is a shortest path of $G''$. The graph $K=G[Y\cup\{d_1,d_2\}]$ is an induced subgraph of $G''$ and contains $D^1$ and $D^2$. Therefore $d_K(d_3,d_1)=d_K(d_3,d_2)=\len{D}/2$, and every shortest path $L$ of $K$ between $d_3$ and $d_i$ is a shortest path of $G''$, so that $L\cup L^i$ is a hole by Fact~\ref{fact:sp}: no interior vertex of $L$ belongs to $L^i$ or is adjacent to a vertex of $V(L^i)\setminus\{d_3,d_i\}$.

We show $X_3\cap V(C)=\emptyset$. A vertex of $D$ is one of $d_1,d_2,d_3$ or an interior vertex of $D^1$ or $D^2$, hence in $F_1\cup F_2$; in either case it is not in $X_3$. A vertex $c\in V(C)\setminus V(D)$ is not adjacent to $d_3$, whose neighbors in $C$ lie in $D$; and it is not adjacent to a vertex $z\ne d_3$ of $F_i$, since $z$ is an interior vertex of a shortest path $L$ of $K$ between $d_3$ and $d_i$ and $c\in V(L^i)\setminus\{d_3,d_i\}$. So $c\notin X_3$. Also $x\notin V(C)$; hence $C$ is a shortest odd hole of $H_\tau$.

Finally let $y$ be a $C$-major vertex of $G$. If $y\notin X_1\cup X_2\cup\{x\}$, then $y$ is a vertex of $G'$ other than $d_1,d_2,d_3,x$, it is not in $F_1\cup F_2\subseteq Y$, and it has a neighbor in the interior of $D$, which is contained in $F_1\cup F_2\cup\{d_3\}$; so $y\in X_3$. Hence $C$ is clean in $H_\tau$. \qed

\section{The formulas and the width of the odd-hole sentence}\label{app:width}

For each disjunct we bound $|V(\theta)|$ with Lemma~\ref{lem:dist}(e); the maximum, $13$, occurs in $\mathrm{CAND}$, inside an interval formula for $d_3,d_i$ nested in an interval formula of $\mathrm{CLEAN}$, where the $8$ guessed vertices, the two ends $u_a,u_b$ and three local variables are in use ($8+2+3$). All bound variables of $\varphi_{\mathrm{OH}}$ are chosen pairwise distinct and distinct from the free variables in whose scope they occur; then $\varphi_{\mathrm{OH}}$ is parameter-safe. For a formula $\mu(w)$ let $Q_0$ be the set of its free variables other than $w$. By Lemma~\ref{lem:dist}(e), an occurrence $\theta$ inside one of $\Reach^\mu_s$, $\Le^\mu_s$, $\Int^\mu_{s,t}$, $\Ev^\mu_s$ and outside the copies of $\mu$ satisfies
\begin{equation}\label{eq:count}
|V(\theta)|\le|Q\cup P_0|+3,
\end{equation}
where $Q=Q_0\cup\{s\}$ (for $\Int$: $Q=Q_0\cup\{s,t\}$) and $P_0$ is the set of parameters of the fixed points that contain the formula. If $\mu$ is quantifier-free, an occurrence inside a copy of $\mu$ has $|V(\theta)|\le|Q\cup P_0|+1$.

\paragraph{$\mathrm{C5}$ and $\mathrm{JEWEL}$.} $\mathrm{C5}$ is $\exists v_1\dots\exists v_5$ followed by a quantifier-free formula; its width is $5$. $\mathrm{JEWEL}$ is $\exists v_1\dots\exists v_5(\chi\wedge\Reach^{\mu}_{v_1}(v_4))$, where $\chi$ is quantifier-free and $\mu(w)$ is $w=v_1\vee w=v_4\vee(\bigwedge_iw\ne v_i\wedge\neg E(w,v_2)\wedge\neg E(w,v_3)\wedge\neg E(w,v_5))$. Here $Q=\{v_1,\dots,v_5\}$, and the body of $\Reach$ has two more variables: width $7$.

\paragraph{$\mathrm{PYR}$.} Let $\mu^S_i(w)$ be $w=s_i\vee w=m_i\vee\varphi_{F_i}(w)$ and $\mu^T_i(w)$ be $w=m_i\vee w=b_i\vee\varphi_{F_i}(w)$, where $\varphi_{F_i}(w)$ says that $w$ is different from and non-adjacent to each of $s_j,s_k,b_j,b_k$. Write $\Int_{S_i}$ for $\Int^{\mu^S_i}_{s_i,m_i}$ and $\Int_{T_i}$ for $\Int^{\mu^T_i}_{m_i,b_i}$. Then $\mathrm{PYR}$ is
\begin{align*}
\exists\bar b\,\exists\bar s\,\exists\bar m\Bigl[&\pi_1\wedge\exists a\,\pi_2\wedge\bigwedge_i\bigl(\Reach^{\mu^S_i}_{s_i}(m_i)\wedge\Reach^{\mu^T_i}_{m_i}(b_i)\bigr)\\
&\wedge\bigwedge_i\forall z\forall z'\bigl(\Int_{S_i}(z)\wedge\Int_{T_i}(z')\\
&\qquad\qquad\rightarrow(z=z'\rightarrow z=m_i)\wedge(E(z,z')\rightarrow z=m_i\vee z'=m_i)\bigr)\\
&\wedge\bigwedge_{i<j}\ \bigwedge_{A\in\{S_i,T_i\},\,B\in\{S_j,T_j\}}\forall z\forall z'\bigl(\Int_A(z)\wedge\Int_B(z')\\
&\qquad\qquad\rightarrow z\ne z'\wedge(E(z,z')\rightarrow z=b_i\wedge z'=b_j)\bigr)\Bigr],
\end{align*}
with $\pi_1$, $\pi_2$ quantifier-free formulas for (P1), (P2); the last two lines are (P4) by Lemma~\ref{lem:allpaths}. The formula in the square brackets has the nine free variables $\bar b,\bar s,\bar m$, and $\exists a\,\pi_2$ has $s_1,s_2,s_3,b_1,b_2,b_3$. A family with index $i$ mentions six variables ($s_j,s_k,b_j,b_k$, and two of $s_i,m_i,b_i$). The two families with index $i$ mention seven variables together, and two families with indices $i\ne j$ mention the eight variables $\bar s,\bar b,m_i,m_j$; with $z,z'$ this gives occurrences with at most $10$ variables in the last line. Inside an interval formula, $|Q|=6$ and \eqref{eq:count} gives at most $9$. So $\mathrm{PYR}$ has width $10$.

\paragraph{$\mathrm{CLEAN}$.} For a formula $\mu(w)$ defining $H$, $\mathrm{CLEAN}(H)$ is $\exists u_1\exists u_2\exists u_3$ followed by the conjunction of: $\mu(u_a)$ and $u_a\ne u_b$, $\neg E(u_a,u_b)$ for $a\ne b$; $\Reach^\mu_{u_1}(u_2)$ and $\Reach^\mu_{u_1}(u_3)$; the statement that an odd number of $\Ev^\mu_{u_1}(u_2)$, $\Ev^\mu_{u_2}(u_3)$, $\Ev^\mu_{u_3}(u_1)$ fail; and, for each of the three pairs of paths, with common end $u$, a formula such as
\[\forall z\forall z'\bigl(\Int^\mu_{u_1,u_2}(z)\wedge\Int^\mu_{u_2,u_3}(z')\rightarrow(z=z'\rightarrow z=u_2)\wedge(E(z,z')\rightarrow z=u_2\vee z'=u_2)\bigr).\]
The displayed occurrences have the variables $z,z',u_1,u_2,u_3$ and $Q_0$: at most $|Q_0|+5$. Inside $\Int^\mu_{u_a,u_b}$ we have $Q=Q_0\cup\{u_a,u_b\}$, and \eqref{eq:count} gives at most $|Q_0|+5$ outside the copies of $\mu$; inside $\Reach$ and $\Ev$, at most $|Q_0|+4$.

\paragraph{$\mathrm{HEAVY}$.} Here $\mu(w)$ is $\bigvee_iw=c_i\vee(\neg E(w,c_2)\wedge\neg E(w,c_3))$, which is quantifier-free with $Q_0=\{c_1,\dots,c_4\}$, and $\mathrm{HEAVY}$ is $\exists\bar c$ followed by a quantifier-free formula and $\mathrm{CLEAN}$: width $9$.

\paragraph{$\mathrm{CAND}$.} Let $Q_0$ be the eight variables of $\tau$. Quantifier-free formulas $\mu_{G'}(w)$, $\varphi_Y(w)$ and $\mu_K(w):=\varphi_Y(w)\vee w=d_1\vee w=d_2$ define $G'$, $Y$ and $K$. Put $\varphi_{F_i}(w):=\varphi_Y(w)\wedge\Int^{\mu_K}_{d_3,d_i}(w)$,
\begin{align*}
\varphi_{X_3}(w):={}&\mu_{G'}(w)\wedge\bigwedge_{v\in\{d_1,d_2,d_3,x\}}w\ne v\wedge\neg\varphi_{F_1}(w)\wedge\neg\varphi_{F_2}(w)\\
&\wedge\exists w''\bigl(E(w,w'')\wedge(\varphi_{F_1}(w'')\vee\varphi_{F_2}(w'')\vee w''=d_3)\bigr),
\end{align*}
and $\mu_H(w):=\mu_{G'}(w)\wedge w\ne x\wedge\neg\varphi_{X_3}(w)$. Then $\mathrm{CAND}$ is $\exists\tau$ followed by the conjunction of a quantifier-free formula, $\varphi_Y(d_3)$, $\Le^{\mu_K}_{d_3}(d_1,d_2)\wedge\Le^{\mu_K}_{d_3}(d_2,d_1)$ and $\mathrm{CLEAN}$ for $\mu_H$. The two $\Le$ formulas have $Q=Q_0$: at most $11$ by \eqref{eq:count}. In $\mathrm{CLEAN}$, the occurrences outside the copies of $\mu_H$ have at most $|Q_0|+5=13$ variables, as computed above. Consider a copy of $\mu_H(v)$ inside $\Int^{\mu_H}_{u_a,u_b}$, so that $P_0\subseteq Q:=Q_0\cup\{u_a,u_b\}$. An occurrence in this copy outside the formulas $\Int^{\mu_K}_{d_3,d_i}$ has its free variables in $Q_0\cup\{v,w''\}$, hence $|V(\theta)|\le|Q|+2=12$. An occurrence inside $\Int^{\mu_K}_{d_3,d_i}$ has, by Lemma~\ref{lem:dist}(e) with $Q_0$ in place of $Q$, at most three free variables outside $Q_0$ and all its parameters in $Q$, hence $|V(\theta)|\le|Q|+3=13$; the variable $v$ is neither free in it nor a parameter. The copies of $\mu_H$ inside $\Reach$ and $\Ev$ have one variable fewer in $Q$. So $\mathrm{CAND}$ has width at most $13$.

\paragraph{Proof of Theorem~\ref{thm:main}(c).} By the counts above, $\varphi_{\mathrm{OH}}$ is parameter-safe of width at most $\max(5,7,10,9,13)=13$. Replacing each atom $E(x,y)$ by $x\ne y\wedge\neg E(x,y)$ changes no set $V(\theta)$ of an occurrence that is not inside a replaced atom, and an occurrence inside a replaced atom has the same set $V$ as that atom; so $\overline{\varphi}_{\mathrm{OH}}$ is parameter-safe of width at most $13$. If $G$ and $H$ satisfy the same sentences of $\FO^{13}$, Lemma~\ref{lem:inv} gives $G\models\varphi_{\mathrm{OH}}\Leftrightarrow H\models\varphi_{\mathrm{OH}}$ and the same for $\overline{\varphi}_{\mathrm{OH}}$; now apply parts (a) and (b). \qed

\section{Long odd holes: proof of Theorem~\ref{thm:further}(a)}\label{app:long}

Fix an integer $\ell\ge5$. A path or hole is \emph{long} if its length is at least $\ell$; a \emph{shortest long odd hole} is a long odd hole of minimum length. We follow~\cite{CSS21}, with the statement numbers of its arXiv version. Plan: Section~\ref{app:long}.1 shows that the long-pyramid test of~\cite[2.3]{CSS21} works for every choice of shortest paths (Lemmas~\ref{lem:lpyr} and~\ref{lem:lpyrall}); Section~\ref{app:long}.2 builds $\varphi_\ell$ as in Section~\ref{sec:odd}, with the remote base of~\cite{CSS21} in place of the $8$-tuple. For a hole $C$, $C$-major vertices and clean holes are defined as in Section~\ref{sec:odd}.

\paragraph{Definitions from~\cite[Sect.~2]{CSS21}.} Let $Q_1,Q_2$ be paths of $G$ between the same vertices $u,v$, one of odd and one of even length, and let $P$ be a long path between $u$ and $v$ such that no interior vertex of $P$ belongs to or has a neighbor in the interior of $Q_1$ or of $Q_2$. The subgraph induced on $V(P\cup Q_1\cup Q_2)$ is a \emph{long jewel} of \emph{order} $\max(|V(Q_1)|,|V(Q_2)|)$. As $Q_1,Q_2$ are induced and one of them has length at least $2$, $u$ and $v$ are non-adjacent; so $P\cup Q_1$ and $P\cup Q_2$ are long holes, and one of them is odd. A \emph{long pyramid} with \emph{apex} $v_0$ and \emph{base} $\{v_1,v_2,v_3\}$ is the subgraph induced on $V(P_1\cup P_2\cup P_3)$, where $P_i$ is a path between $v_0$ and $v_i\ne v_0$, the three paths are pairwise disjoint except for $v_0$, at least two of them are long, $v_1,v_2,v_3$ are pairwise adjacent, and for $i<j$ the only edge between $V(P_i)\setminus\{v_0\}$ and $V(P_j)\setminus\{v_0\}$ is $v_iv_j$. Two of the paths have lengths of the same parity; with the edge joining their ends they form an odd hole, which is long because one of the two paths is long. We call $G$ an \emph{$\ell$-candidate} if it has no long pyramid, no long jewel of order at most $\ell+2$ and no long odd hole of length at most $2\ell+2$; then every long odd hole of $G$ has length at least $2\ell+3$. Induced subgraphs of $\ell$-candidates are $\ell$-candidates.

\begin{fact}[{\cite[3.2]{CSS21}}]\label{fact:lsp}
Let $G$ be an $\ell$-candidate and $C$ a clean shortest long odd hole in $G$. Let $u,v\in V(C)$ be distinct and non-adjacent, and let $L_1,L_2$ be the two subpaths of $C$ joining $u,v$, where $\len{L_1}<\len{L_2}$. Then $L_1$ is a shortest path in $G$ between $u$ and $v$, and for every shortest path $P$ in $G$ between $u$ and $v$, $P\cup L_2$ is a clean shortest long odd hole in $G$.
\end{fact}

\paragraph{Bases and catching~\cite[Sect.~5, 6]{CSS21}.} Let $C$ be a shortest long odd hole of an $\ell$-candidate $G$ that is not clean. A \emph{base} is a pair $(x,D)$ where $x$ is $C$-major, $D$ is a path of $C$ whose ends $d_1,d_2$ are adjacent to $x$ and whose internal vertices are not, and $D$ is maximal under inclusion among the paths of $C$ with this property for some $C$-major vertex. A base exists: a $C$-major vertex has two neighbors in $C$. The base is \emph{remote} if $D$ has length at least $2\ell$ and no $C$-major vertex other than $x$ has a neighbor $w\in V(C)$ with $d_C(w,d_i)<\ell$ for some $i$. A path $P$ of $C$ \emph{catches} a vertex $v$ if $v\notin V(P)$ and $v$ is adjacent to an internal vertex of $P$; a path of $C$ catches no vertex of $C$. The \emph{cost} of a set of paths of $C$ is the number of vertices of their union.

\begin{fact}[{\cite[6.3]{CSS21}}]\label{fact:catch}
Let $C$ be a shortest long odd hole in an $\ell$-candidate $G$, and let $(x,D)$ be a remote base. Then there is a set of paths of $C$ with cost at most $16\ell+28$ such that every $C$-major vertex non-adjacent to $x$ is caught by one of them.
\end{fact}

\subsection{Long pyramids}
The test for long pyramids of~\cite[2.3]{CSS21} picks up to six shortest paths. The two claims in its proof are stated there for all vertices of the new paths, including their guessed parts, and the proof of the second is omitted; we state and prove what the argument needs, for every pick.

Let $\Pi$ be a long pyramid of $G$ with the fewest vertices, with apex $v_0$ and base $\{v_1,v_2,v_3\}$, formed by $P_1,P_2,P_3$. A \emph{marking} of $\Pi$ consists of vertices $m_i\in V(P_i)$ that divide $P_i$ into two paths whose lengths differ by at most one, and of the paths $A_i,B_i$: if $P_i$ is long, $A_i$ and $B_i$ are the subpaths of $P_i$ of length $\ell$ with one end $v_0$, respectively $v_i$; otherwise $A_i=B_i=P_i$. Let $a_i$ be the end of $A_i$ other than $v_0$, $b_i$ the end of $B_i$ other than $v_i$, and $X=\{m_1,m_2,m_3\}\cup\bigcup_iV(A_i)\cup V(B_i)$. For $c\in\{a_i,b_i\}$, a path $T$ of $G$ between $m_i$ and $c$ is \emph{eligible} if no interior vertex of $T$ belongs to $X$ or has a neighbor in $X\setminus\{m_i,c\}$.

\begin{lemma}\label{lem:lpyr}
Let $\Pi$ be a long pyramid of $G$ with the fewest vertices, with a marking. Let $i\in\{1,2,3\}$, and let $c=a_i$ with $m_i\notin V(A_i)$, or $c=b_i$ with $m_i\notin V(B_i)$. Let $\sigma$ be the subpath of $P_i$ between $m_i$ and $c$. Then $\sigma$ is eligible. Moreover, for every eligible path $T$ between $m_i$ and $c$ with $\len{T}\le\len{\sigma}$: $\len{T}=\len{\sigma}$, and replacing $\sigma$ by $T$ in $P_i$ gives a path $P_i'$ such that $P_i'$ and the other two paths form a long pyramid with the fewest vertices, with the same apex and base, of which the same $m_j,A_j,B_j$ ($j=1,2,3$) form a marking.
\end{lemma}
\begin{proof}
Idea: if the interior of an eligible path $T$ touched the other two paths, the first touching vertex would give a long pyramid with fewer vertices (Cases 1--3 below); so it does not, and replacing $\sigma$ by $T$ cannot lose vertices, with equality forced. Let $i=1$, and let $Q_1,R_1$ be the subpaths of $P_1$ from $m_1$ to $v_0$ and to $v_1$, of lengths $q,r$ with $|q-r|\le1$. As $m_1\notin V(A_1)$ or $m_1\notin V(B_1)$, $P_1$ is long and $q>\ell$ or $r>\ell$; hence $q,r\ge\ell$, $A_1\subseteq Q_1$, $B_1\subseteq R_1$, and $\len{\sigma}$ is $q-\ell$ or $r-\ell$. Let $O=G[V(P_2)\cup V(P_3)]$; it is a hole, consisting of the path $\Lambda$ that runs from $v_2$ along $P_2$ to $v_0$ and along $P_3$ to $v_3$, and of the edge $v_2v_3$. We use repeatedly:
\begin{enumerate}[(a)]
\item the only edges between $V(P_1)\setminus\{v_0\}$ and $V(O)\setminus\{v_0\}$ are $v_1v_2$ and $v_1v_3$, and the only neighbor of $v_0$ in $P_1$ is its neighbor along $P_1$. So a vertex of $P_1$ at distance at least $2$ from $v_0$ along $P_1$ and different from $v_1$ has no neighbor in $V(O)$; this applies to $m_1$, $a_1$, $b_1$ and all vertices of $\sigma$, since $\ell\ge2$.
\end{enumerate}
\emph{$\sigma$ is eligible.} Its interior vertices lie on $P_1$ strictly between $m_1$ and $c$, and $X\cap V(P_1)=V(A_1)\cup V(B_1)\cup\{m_1\}$ contains none of them. Their neighbors in $P_1$ are vertices of $\sigma$, and by (a) they have no neighbors in $V(O)$; as $X\subseteq V(P_1)\cup V(O)$, they have no neighbor in $X\setminus\{m_1,c\}$.

Now let $T$ be eligible with $\len{T}\le\len{\sigma}$, and let $T^\circ$ be its interior.
\begin{enumerate}[(a)]\setcounter{enumi}{1}
\item $T^\circ$ is disjoint from $X$ and has no neighbor in $\{v_0,v_1,v_2,v_3\}$, in $V(A_j)\cup V(B_j)$ for $j=2,3$, in $V(A_1)\setminus\{a_1\}$ or in $V(B_1)\setminus\{b_1\}$. Indeed these sets are contained in $X\setminus\{m_1,c\}$: $m_1$ lies in $V(A_1)$ only if $m_1=a_1$, and in $V(B_1)$ only if $m_1=b_1$; and $a_1\notin V(B_1)$, $b_1\notin V(A_1)$, because $P_1$ has length $q+r\ge2\ell+1$.
\end{enumerate}
\emph{Claim: no vertex of $T^\circ$ belongs to $V(O)$ or has a neighbor in $V(O)$.} Suppose not. A vertex of $O$ has a neighbor in $O$, so some vertex of $T^\circ$ has a neighbor in $V(O)$. Let $S$ be the shortest subpath of $T$ with one end $m_1$ whose other end $s$ has a neighbor in $V(O)$. By (a), $s\ne m_1$ and $s\ne c$, so $s\in T^\circ$ and
\begin{equation}\label{eq:S}
|E(S)|\le\len{T}-1\le\max(q,r)-\ell-1\le\min(q,r)-\ell.
\end{equation}
No vertex of $S$ other than $s$ has a neighbor in $V(O)$, and therefore $V(S)\cap V(O)=\emptyset$. By (b), a neighbor $t$ of $s$ in $V(O)$ is not $v_0$, $v_2$ or $v_3$ and lies on no $A_j$ or $B_j$; as $P_j=A_j$ when $P_j$ is not long, $t$ lies on a long path $P_j$ ($j\in\{2,3\}$), and the subpaths of $P_j$ from $t$ to $v_0$ and from $t$ to $v_j$ contain $A_j$ and $B_j$. Hence:
\begin{enumerate}[(a)]\setcounter{enumi}{2}
\item for every neighbor $t$ of $s$ in $V(O)$, on $P_j$ say, the subpaths of $P_j$ from $t$ to $v_0$ and from $t$ to $v_j$ are long; hence so are both subpaths of $\Lambda$ from $t$ to an end of $\Lambda$.
\item The only edges between $V(S)\cup V(R_1)$ and $V(O)$ are those at $s$ and $v_1v_2$, $v_1v_3$; the only edges between $V(S)\cup(V(Q_1)\setminus\{v_0\})$ and $V(O)\setminus\{v_0\}$ are those at $s$; and the only neighbor of $v_0$ in $V(S)\cup V(Q_1)$ is its neighbor in $Q_1$. This follows from (a), (b) and the choice of $S$, since $q,r\ge2$.
\item Every induced path from $s$ to $v_1$ in $G[V(S)\cup V(R_1)]$ contains $B_1$, and every induced path from $s$ to $v_0$ in $G[V(S)\cup V(Q_1)]$ contains $A_1$; so these paths are long. Indeed, by (b) and since $P_1$ is induced, the vertices of $V(B_1)\setminus\{b_1\}$ have, in the first graph, neighbors only in $V(B_1)$, and $s\notin V(B_1)$; so the path enters $B_1$ at $b_1$ and continues along $B_1$. The same holds for $A_1$.
\end{enumerate}
Let $x$ and $y$ be the first and the last neighbor of $s$ along $\Lambda$; they are internal vertices of $\Lambda$. If $x\ne y$ and $x,y$ are adjacent, they are consecutive on $\Lambda$ and $s$ has no other neighbor in $V(O)$. So one of three cases holds.

\emph{Case 1: $x=y$.} Let $T_2,T_3$ be the subpaths of $\Lambda$ from $x$ to $v_2$ and to $v_3$, and let $T_1$ consist of the edge $xs$ and an induced path from $s$ to $v_1$ in $G[V(S)\cup V(R_1)]$. By (d), $T_1$ is an induced path that meets $V(O)$ only in $x$, and the only edges between $V(T_1)\setminus\{x\}$ and $V(O)\setminus\{x\}$ are $v_1v_2,v_1v_3$. As $O$ is a hole, the only edge between $V(T_2)\setminus\{x\}$ and $V(T_3)\setminus\{x\}$ is $v_2v_3$. By (c) and (e) the three paths are long. So they form a long pyramid with apex $x$ and base $\{v_1,v_2,v_3\}$. It has at most $|V(O)|+|V(S)\cup V(R_1)|\le|V(O)|+|E(S)|+r+1$ vertices, while $\Pi$ has $|V(O)|+q+r$; by~\eqref{eq:S}, $|E(S)|\le q-\ell\le q-2$, a contradiction to the choice of $\Pi$.

\emph{Case 2: $x\ne y$, non-adjacent.} Let $T_2$ consist of the edge $sx$ and the subpath of $\Lambda$ from $x$ to $v_2$, $T_3$ of the edge $sy$ and the subpath of $\Lambda$ from $y$ to $v_3$, and let $T_1$ be an induced path from $s$ to $v_1$ in $G[V(S)\cup V(R_1)]$. All neighbors of $s$ on $\Lambda$ lie between $x$ and $y$, so $T_2,T_3$ are induced paths; as $x,y$ are distinct and non-adjacent and $O$ is a hole, the only edge between $V(T_2)\setminus\{s\}$ and $V(T_3)\setminus\{s\}$ is $v_2v_3$. By (d), $V(T_1)\setminus\{s\}$ is disjoint from $V(O)$ and joined to it only by $v_1v_2,v_1v_3$. By (c) and (e) the paths are long. So they form a long pyramid with apex $s$, with at most $|V(O)|+|E(S)|+r+1$ vertices; a contradiction as in Case 1.

\emph{Case 3: $x\ne y$, adjacent.} Then $x,y$ lie on the same path $P_j$, as neither is $v_0$; let $t_1\in\{x,y\}$ be the one closer to $v_0$ along $P_j$ and $t_2$ the other. Let $U_1$ be the subpath of $P_j$ from $v_0$ to $t_1$, $U_2$ the path from $v_0$ to $t_2$ in $O$ that avoids $t_1$, and $U_3$ an induced path from $v_0$ to $s$ in $G[V(S)\cup V(Q_1)]$. As $O$ is a hole, $U_1$ and $U_2$ share only $v_0$ and the only edge between $V(U_1)\setminus\{v_0\}$ and $V(U_2)\setminus\{v_0\}$ is $t_1t_2$. By (d), $U_3$ meets $V(O)$ only in $v_0$, and the only edges between $V(U_3)\setminus\{v_0\}$ and $V(O)\setminus\{v_0\}$ are $st_1,st_2$. By (c) and (e) the paths are long. So they form a long pyramid with apex $v_0$ and base $\{s,t_1,t_2\}$. It has at most $|V(O)|+|V(S)\cup V(Q_1)|-1\le|V(O)|+|E(S)|+q$ vertices, and $|E(S)|\le r-\ell<r$ by~\eqref{eq:S}; a contradiction. This proves the claim.

\emph{Replacing $\sigma$.} Let $W$ consist of the vertices of $P_1$ outside the interior of $\sigma$ and of $T^\circ$. The graph $G[W]$ is connected; let $P_1'$ be an induced path from $v_0$ to $v_1$ in it. By (a), (b) and the claim, $P_1'$ meets $V(O)$ only in $v_0$, and the only edges between $V(P_1')\setminus\{v_0\}$ and $V(O)\setminus\{v_0\}$ are $v_1v_2,v_1v_3$. By (b), in $G[W]$ the vertices of $V(A_1)\setminus\{a_1\}$ have neighbors only in $V(A_1)$, so $P_1'$ contains $A_1$ and is long. So $P_1',P_2,P_3$ form a long pyramid, with at most
\[|V(O)|+|W|-1\le|V(O)|+q+r-(\len{\sigma}-\len{T})\]
vertices. By the choice of $\Pi$ equality holds throughout: $\len{T}=\len{\sigma}$, $T^\circ$ is disjoint from the vertices of $P_1$ outside the interior of $\sigma$, and $V(P_1')=W$. Thus $G[W]$ is a path with $|W|-1$ edges, and the path obtained from $P_1$ by replacing $\sigma$ by $T$, which has vertex set $W$, equals $P_1'$. The new pyramid has the fewest vertices; $m_1$ divides $P_1'$ into paths of lengths $q$ and $r$, and $A_1,B_1$ are the end segments of $P_1'$ of length $\ell$.
\end{proof}

A \emph{pyramid guess} consists of vertices $v_0,v_i,m_i$ and of paths $A_i$ from $v_0$ to $a_i$ and $B_i$ from $b_i$ to $v_i$ ($i=1,2,3$), each either of length $\ell$ or with $A_i=B_i$ a path from $v_0$ to $v_i$ of length less than $\ell$ that contains $m_i$; let $X$ be the set of all vertices of the guess. There is a \emph{family} for each pair $(i,c)$ with $c=a_i$ and $m_i\notin V(A_i)$, or $c=b_i$ and $m_i\notin V(B_i)$: the set of shortest paths between $m_i$ and $c$ in $G[E_{i,c}\cup\{m_i,c\}]$, where $E_{i,c}$ is the set of vertices outside $X$ with no neighbor in $X\setminus\{m_i,c\}$. These are the eligible paths of minimum length. Let $\mathrm{LPYR}_\ell$ be the statement that for some pyramid guess all families are non-empty and, for every choice of one path from each family, the interiors of the chosen paths are pairwise disjoint with no edges between them, and the three subgraphs $U_i$, the union of $A_i$, $B_i$ and the chosen paths with index $i$, are induced paths between $v_0$ and $v_i$ that form a long pyramid with apex $v_0$ and base $\{v_1,v_2,v_3\}$.

The interior of a chosen path is disjoint from $X$ and joined to $X$ only at the ends of the path. So, once the interiors of the chosen paths are pairwise disjoint with no edges between them, whether the $U_i$ are induced paths forming a pyramid is a first-order condition on the vertices of the guess (it does not depend on the choice), and $U_i$ is long exactly if $A_i$ has length $\ell$. The condition on the interiors relates vertices of two different families. By Lemmas~\ref{lem:allpaths} and~\ref{lem:dist}, $\mathrm{LPYR}_\ell$ is expressed by an $\FP$ sentence, a disjunction over the finitely many shapes of a guess.

\begin{lemma}\label{lem:lpyrall}
For every finite graph $G$, $\mathrm{LPYR}_\ell$ holds in $G$ if and only if $G$ has a long pyramid.
\end{lemma}
\begin{proof}
If $\mathrm{LPYR}_\ell$ holds, one choice of paths exists and gives a long pyramid. Conversely let $\Pi$ be a long pyramid with the fewest vertices, with a marking; the marking is a pyramid guess. By Lemma~\ref{lem:lpyr}, for each family the subpath $\sigma$ of $P_i$ is eligible and no eligible path is shorter, so the family is non-empty and consists of eligible paths of length $\len{\sigma}$. Given a choice of one path from each family, replace the subpaths $\sigma$ by the chosen paths one family at a time. By Lemma~\ref{lem:lpyr}, after each replacement we have a long pyramid with the fewest vertices and the same marking, hence the same set $X$ and the same families, so the lemma applies again. At the end the paths of the pyramid are the $U_i$; the interiors of the chosen paths are subpaths of them that are pairwise separated by vertices of $X$, so they are disjoint with no edges between them.
\end{proof}

\subsection{The sentence}
Let $\mathrm{SHORT}_\ell$ say that $G$ has an odd hole of length between $\ell$ and $2\ell+2$; it is first-order. Let $\mathrm{LJEWEL}_\ell$ say that there are paths $Q_1,Q_2$ between vertices $u,v$, one of odd and one of even length, each with at most $\ell+2$ vertices, and a path $R$ of length $\ell-2$ from $u$ to a vertex $w$, such that no vertex of $V(R)\setminus\{u\}$ belongs to or has a neighbor in $V(Q_1\cup Q_2)\setminus\{u\}$, and such that $w$ and $v$ are joined by a path in $G[X'\cup\{w,v\}]$, where $X'$ is the set of vertices different from and non-adjacent to every vertex of $V(Q_1\cup Q_2\cup R)\setminus\{v,w\}$; this is the test of~\cite[2.2]{CSS21}, and it is expressed with $\Reach$.

For a tuple $\bar r=(r_0,\dots,r_n)$ of vertices, a vertex is \emph{caught} by $\bar r$ if it is not among $r_0,\dots,r_n$ and is adjacent to some $r_j$ with $0<j<n$. Let $N=16\ell+28$. A \emph{shape} is a set of sequences of distinct indices in $\{1,\dots,N\}$; a vertex is caught by a tuple $\bar f=(f_1,\dots,f_N)$ with shape $\varsigma$ if it is caught by $(f_{i_0},\dots,f_{i_n})$ for some sequence $(i_0,\dots,i_n)$ in $\varsigma$. Given $x$, tuples $\bar r^1,\bar r^2$ of length $2\ell+1$, a tuple $\bar f$ with a shape, and a vertex $d_0$, define: $d_1,d_2$, the middle entries of $\bar r^1,\bar r^2$; $H$, obtained from $G$ by deleting the vertices other than $x$ caught by $\bar r^1$ or $\bar r^2$; $G_2$, obtained from $H$ by deleting the vertices other than $x$ caught by $\bar f$; $Z$, the set consisting of $x$ and its neighbors in $G_2$; $K_i=G_2[(V(G_2)\setminus Z)\cup\{d_i,d_0\}]$ and $D_i=I_{K_i}(d_i,d_0)\setminus\{d_i,d_0\}$ for $i=1,2$; $Y$, the set of vertices of $G_2$ not in $D_1\cup D_2\cup\{d_0,d_1,d_2\}$ with a neighbor in $D_1\cup D_2\cup\{d_0\}$; and $G_3=G_2-(Y\cup\{x\})$. The sets $D_i$ and $Y$ are those of~\cite[7.1]{CSS21}; they are defined from all shortest paths. Unlike~\cite[7.2]{CSS21} as printed, $G_2$ keeps $x$; and below we apply Fact~\ref{fact:lsp} in a graph in which $C$ is clean, where~\cite[7.1]{CSS21} applies it in $G$. Put
\begin{align*}
\varphi_\ell:={}&\mathrm{SHORT}_\ell\vee\mathrm{LJEWEL}_\ell\vee\mathrm{LPYR}_\ell\vee\mathrm{CLEAN}_{\ge\ell}(G)\vee\exists x\exists\bar r^1\exists\bar r^2\,\mathrm{CLEAN}_{\ge\ell}(H-x)\\
&\vee\bigvee_{\varsigma}\exists x\exists\bar r^1\exists\bar r^2\exists\bar f\exists d_0\,\mathrm{CLEAN}_{\ge\ell}(G_3).
\end{align*}
Membership in $H$, $G_2$, $G_3$ is defined by $\FP$ formulas (first-order formulas and $\Int$), so $\varphi_\ell$ is an $\FP$ sentence by Lemmas~\ref{lem:dist} and~\ref{lem:allpaths}; the condition that the sum of three distances is at least $\ell$ is first-order in the relations of Lemma~\ref{lem:dist}.

\paragraph{Soundness.} $\mathrm{SHORT}_\ell$ exhibits a long odd hole. If $\mathrm{LJEWEL}_\ell$ holds, let $T$ be a shortest path from $w$ to $v$ in $G[X'\cup\{w,v\}]$. No vertex of $V(R)\setminus\{u\}$ is equal or adjacent to $v$, and $u,v$ are non-adjacent; and the interior of $T$ is disjoint from $V(R)$ and has no neighbor in $V(R)\setminus\{w\}$. So $P=R\cup T$ is a path from $u$ to $v$ of length at least $\ell$, and no interior vertex of $P$ belongs to or has a neighbor in the interior of $Q_1$ or $Q_2$. So $G$ has a long jewel and a long odd hole. If $\mathrm{LPYR}_\ell$ holds, $G$ has a long pyramid and a long odd hole. If one of the last three disjuncts holds, an induced subgraph of $G$ has an odd hole of length at least $\ell$ by Lemma~\ref{lem:clean}(a).

\paragraph{Completeness.} Let $G$ have a long odd hole. If $G$ is not an $\ell$-candidate, then $\mathrm{SHORT}_\ell$ holds, or $G$ has a long pyramid and $\mathrm{LPYR}_\ell$ holds (Lemma~\ref{lem:lpyrall}), or $G$ has a long jewel of order at most $\ell+2$ formed by $Q_1,Q_2,P$; in the last case take for $R$ the subpath of $P$ of length $\ell-2$ with end $u$: it satisfies the condition on $R$ because $P$ is induced and has length at least $\ell$, and the rest of $P$ joins $w$ to $v$ in $G[X'\cup\{w,v\}]$, so $\mathrm{LJEWEL}_\ell$ holds. So let $G$ be an $\ell$-candidate and $C$ a shortest long odd hole; it has length $2n+1\ge2\ell+3$.

\emph{(i)} We first note: if $G^*$ is an induced subgraph of $G$ in which $C$ is a clean shortest long odd hole, then $\mathrm{CLEAN}_{\ge\ell}(G^*)$ holds. Indeed $G^*$ is an $\ell$-candidate; let $\cC$ be the set of its clean shortest long odd holes. They have length $2n+1$, and by Fact~\ref{fact:lsp} the set $\cC$ satisfies the hypothesis of Lemma~\ref{lem:clean}(b), which gives $\mathrm{CLEAN}_{\ge2n+1}(G^*)$.

If $C$ is clean in $G$, the fourth disjunct holds by (i). Otherwise let $(x,D)$ be a base, with ends $d_1,d_2$.

\emph{(ii)} For every induced subgraph $G^*$ of $G$ that contains $C$ and $x$, $(x,D)$ is a base for $C$ in $G^*$, since the $C$-major vertices of $G^*$ are $C$-major in $G$. If $(x,D)$ is a remote base in $G^*$, then every $C$-major vertex $y\ne x$ of $G^*$ has a neighbor in the interior of $D$: otherwise, as $y$ has at least two neighbors in $C$ and none within distance less than $\ell$ of $d_1$ or $d_2$ along $C$, the path of $C$ that contains $D$ and ends at the nearest neighbors of $y$ on either side contradicts the maximality of $D$. Also, $D$ then has even length: the hole induced on $V(D)\cup\{x\}$ is long, and it is shorter than $C$, because the neighbors of $x$ in $C$ lie on the other path of $C$ between $d_1$ and $d_2$, which therefore has at least four vertices as $x$ is $C$-major; so this hole is even.

Let $\bar r^1,\bar r^2$ list the vertices of the paths of $C$ of length $2\ell$ with middle vertices $d_1,d_2$. No vertex of $C$ is caught, so $H$ contains $C$ and $x$. If $x$ is the only $C$-major vertex of $H$, then $C$ is clean in $H-x$ and the fifth disjunct holds by (i). Otherwise no $C$-major vertex of $H$ other than $x$ has a neighbor $w\in V(C)$ with $d_C(w,d_i)<\ell$, since such $w$ are internal vertices of the two paths; and $D$ has length at least $2\ell$, since otherwise every vertex of $D$ is within distance less than $\ell$ of $d_1$ or $d_2$ and a $C$-major vertex $y\ne x$ of $H$ contradicts the maximality of $D$ as in (ii). So $(x,D)$ is a remote base in $H$. By Fact~\ref{fact:catch}, applied in $H$, there is a set of paths of $C$ of cost at most $N$ that catches every $C$-major vertex of $H$ non-adjacent to $x$; let $\bar f$ list the vertices of their union (repeating one if there are fewer than $N$), with the shape that records the paths. Then $G_2$ contains $C$ and $x$, the pair $(x,D)$ is a remote base in $G_2$, and every $C$-major vertex of $G_2$ other than $x$ is adjacent to $x$, that is, lies in $Z$. Let $d_0$ be the middle vertex of $D$ and $D^i$ the subpath of $D$ between $d_i$ and $d_0$.

\emph{(iii)} The graph $G''=G_2[(V(G_2)\setminus Z)\cup V(C)]$ contains no $C$-major vertex, so $C$ is a clean shortest long odd hole of the $\ell$-candidate $G''$. By Fact~\ref{fact:lsp}, $D^i$ is a shortest path of $G''$. The interior of $D$ is disjoint from $Z$, so $K_i$ is an induced subgraph of $G''$ that contains $D^i$; hence every shortest path $L$ of $K_i$ between $d_i$ and $d_0$ is a shortest path of $G''$, and by Fact~\ref{fact:lsp} its union with the other path $L^i$ of $C$ between $d_i$ and $d_0$ is a hole. So the vertices of $D_i$ do not belong to $L^i$ and have no neighbors in $V(L^i)\setminus\{d_i,d_0\}\supseteq V(C)\setminus V(D)$, and the interior of $D$ is contained in $D_1\cup D_2\cup\{d_0\}$. It follows that $Y\cap V(C)=\emptyset$: a vertex of $D$ is in $D_1\cup D_2\cup\{d_0,d_1,d_2\}$, and a vertex of $V(C)\setminus V(D)$ has no neighbor in $D_1\cup D_2$, nor is it adjacent to $d_0$, whose neighbors in $C$ lie in $D$. And every $C$-major vertex $y\ne x$ of $G_2$ is in $Y$: it lies in $Z$, hence not in $D_1\cup D_2$, it is not on $C$, and by (ii) it has a neighbor in the interior of $D$. So $C$ is a clean shortest long odd hole of $G_3$, and the last disjunct holds by (i). This proves Theorem~\ref{thm:further}(a). \qed

\section{Even holes: proof of Theorem~\ref{thm:further}(b)}\label{app:even}

We use the cleaning lemmas of~\cite{CKS05} and two tests of~\cite{CL22}. Plan: an even hole on at most $22$ vertices is found directly ($22$ is the bound in the hypothesis of Fact~\ref{fact:eight}); otherwise a cleaning sequence (Lemma~\ref{lem:evenclean}) leaves a graph in which a shortest even hole is good, and test $\mathrm{L5}$ finds it, or has a shallow worst shortcut, and test $\mathrm{L4}$ finds it (Lemma~\ref{lem:tests}). In~\cite{CKS05} graphs carry a parity on their edges and cycles of length three count as holes; we use its results for the parity that is odd on every edge, for which the even holes of~\cite{CKS05} are the holes of even length in our sense.

\paragraph{Definitions from~\cite[Sect.~2, 3]{CKS05}.} Let $C$ be a shortest even hole of $G$, of length $t$. A vertex outside $C$ is \emph{CKS-major} (major in the sense of~\cite{CKS05}) if three of its neighbors in $C$ are pairwise non-adjacent. A \emph{shortcut} across $C$ is a path $P$ of $G$ with distinct non-adjacent ends $u,v\in V(C)$ such that $\len{P}<t/4$ and $\len{P}\le d_C(u,v)$. Let $C_1,C_2$ be the two paths of $C$ between $u$ and $v$, with $\len{C_1}\le\len{C_2}$. The shortcut $P$ is \emph{good} if $P\cup C_1$ or $P\cup C_2$ is an even hole of length $t$, and \emph{bad} otherwise; $C$ is \emph{good} if every shortcut across $C$ is good. A shortcut $P$ is \emph{shallow} if it is bad, no interior vertex of $P$ belongs to or has a neighbor in the interior of $C_2$, and $\len{P}\ge d_C(u,v)-1$. It is \emph{deep} if it is bad and no shallow shortcut has the same interior. A shortcut $u$-$p_1$-$\cdots$-$p_k$-$v$ is \emph{clear} if it is deep, no $p_j$ is in $C$, and there are disjoint paths $Q_1,Q_2$ of $C$, its \emph{attachment paths}, such that $p_1$ is adjacent to every vertex of $Q_1$, $p_k$ is adjacent to every vertex of $Q_2$, there are no other edges between $\{p_1,\dots,p_k\}$ and $V(C)$, both $Q_1,Q_2$ have length at most $2$, both have even length (\emph{even type}) or both have length $1$ (\emph{odd type}), and both have length at most $1$ if $k=1$. The \emph{anchors} of a clear shortcut are the middle vertices of $Q_1,Q_2$ if it is of even type (the vertex itself for a path of length $0$), and the edges $Q_1,Q_2$ if it is of odd type. A bad shortcut $P'$ with ends $u',v'$ is \emph{worse} than a bad shortcut $P$ with ends $u,v$ if $\len{P'}<\len{P}$, or $\len{P'}=\len{P}$ and $d_C(u',v')>d_C(u,v)$; a \emph{worst} shortcut is a bad shortcut such that no bad shortcut is worse.

Whether a path $P$ is a shortcut across $C$, and whether it is good, shallow, deep or clear, and its type and anchors, depend only on the graph $G[V(P)\cup V(C)]$. So these properties are the same in every induced subgraph of $G$ that contains $P$ and $C$; we refer to this as \emph{locality}. Being a worst shortcut depends on the ambient graph.

\begin{fact}[{\cite[proof of 2.5]{CKS05}}]\label{fact:major}
Let $C$ be a shortest even hole of $G$. Then one of the following sets is disjoint from $V(C)$ and contains every CKS-major vertex: the empty set; for some distinct vertices $v_1,\dots,v_9$, the set of vertices different from $v_3,\dots,v_9$ that are adjacent to one of $v_4,v_5,v_8$ or to both $v_1,v_2$; for some vertices $v_1,\dots,v_8$, the set $Y\cup Z\cup\{v_8\}$, where $Y$ is the set of vertices adjacent to all of $v_1,v_2,v_3$, and $Z$ is empty if $v_8\in Y$ and otherwise is the set of vertices outside $Y\cup\{v_1,\dots,v_8\}$ adjacent to every vertex of $Y\cup\{v_8\}$.
\end{fact}
\begin{fact}[{\cite[3.1]{CKS05}}]\label{fact:worst}
Let $C$ be a shortest even hole of $G$ and $P$ a worst shortcut across $C$. Then $P$ has exactly one internal vertex and it is CKS-major, or $P$ is clear, or $P$ is shallow.
\end{fact}
\begin{fact}[{\cite[4.1]{CKS05}}]\label{fact:reroute}
Let $C$ be a shortest even hole of $G$, let $P=u$-$p_1$-$\cdots$-$p_k$-$v$ be a worst shortcut that is clear, and let $R$ be a path of minimum length between $p_1$ and $p_k$ in $G$. Then no interior vertex of $R$ belongs to or has a neighbor in $V(C)$, and $u$-$p_1$-$R$-$p_k$-$v$ is a worst shortcut and is clear.
\end{fact}
\begin{fact}[{\cite[4.2]{CKS05}}]\label{fact:anchor}
Let $C$ be a shortest even hole of $G$ and let $P,Q$ be clear shortcuts of the same type. Then some interior vertex of $P$ belongs to or has a neighbor in the interior of $Q$, or $P$ and $Q$ share an anchor.
\end{fact}
\begin{fact}[{\cite[5.1]{CKS05}; restated as \cite[Lemma~6]{CL22}}]\label{fact:shallow}
Let $C$ be a shortest even hole of $G$ and $P$ a worst shortcut across $C$ that is shallow, with ends $u,v$. Let $C_1,C_2$ be the paths of $C$ between $u$ and $v$, with $\len{C_1}<\len{C_2}$, let $x$ and $y$ be the neighbors of $u$ and $v$ in $C_1$, and $C_3$ the subpath of $C_1$ between $x$ and $y$. Then: (1) every path of $G$ between $u$ and $v$ has length at least $\len{P}$; (2) for every path $P'$ of $G$ between $u$ and $v$ of length $\len{P}$, no interior vertex of $P'$ belongs to or has a neighbor in the interior of $C_2$; (3) every path of $G$ between $x$ and $y$ has length at least $\len{C_3}$; (4) for every path $P''$ of $G$ between $x$ and $y$ of length $\len{C_3}$, no interior vertex of $P''$ belongs to or has a neighbor in $V(C_2)$.
\end{fact}
\begin{fact}[{\cite[proof of Lemma~5]{CL22}}]\label{fact:eight}
Let $G$ be a graph with no even hole on at most $22$ vertices, and let $C$ be a good shortest even hole of $G$. Then there are distinct vertices $v_0,\dots,v_7$ of $C$, cutting $C$ into paths $C_0,\dots,C_7$ of length at least $3$ ($C_i$ between $v_i$ and $v_{i+1}$, indices modulo $8$), such that for every choice of shortest paths $P_i$ of $G$ between $v_i$ and $v_{i+1}$: $\len{P_i}=\len{C_i}$ for all $i$; for all $i$, every path of $G[V(P_i)\cup V(P_{i+1})]$ between $v_i$ and $v_{i+2}$ has length at least $\len{P_i}+\len{P_{i+1}}$; and for all $i,j$ with $j-i\notin\{0,1,7\}$ modulo $8$, the graph $G[V(P_i)\cup V(P_j)]$ is disconnected.
\end{fact}
In~\cite{CL22} the paths $P_i$ are ``arbitrary'' shortest paths; the three steps of the proof use of each $P_i$ only that it is a shortest path between its ends.

\subsection{Cleaning without picks}
Let $\Gamma$ be an induced subgraph of $G$; neighbors and intervals in the following are taken in $\Gamma$. A \emph{cleaning step} on $\Gamma$ deletes one of the following sets.
\begin{itemize}[label=$\bullet$]
\item \emph{Kind M:} one of the two sets of Fact~\ref{fact:major} for $\Gamma$, for nine distinct or for eight arbitrary vertices.
\item \emph{Kind E:} for vertices $v_1,\dots,v_4$ and $r_1,\dots,r_4$, the set $(Y^{\cup}\cup Z)\setminus\{r_1,\dots,r_4\}$, where $Y^{\cup}$ is the set of vertices other than $v_3,v_4$ that belong to or have a neighbor in $I_\Gamma(v_1,v_2)$, and $Z$ is the set of vertices adjacent to $v_3$ or $v_4$.
\item \emph{Kind O:} for vertices $v_1,\dots,v_6$, the set $(Y^{\cup}\cup Z_{34}\cup Z_{56})\setminus\{v_3,\dots,v_6\}$, where $Y^{\cup}$ is the set of vertices that belong to or have a neighbor in $I_\Gamma(v_1,v_2)$ and $Z_{ab}$ is the set of vertices adjacent to both $v_a$ and $v_b$.
\end{itemize}
The algorithms of~\cite[4.3, 4.4]{CKS05} use, in place of $I_\Gamma(v_1,v_2)$, one shortest path between $v_1$ and $v_2$. A \emph{cleaning sequence} consists of at most one step of kind M on $G$, followed by at most one step of each of the kinds E and O, in either order, each on the graph left by the steps before it; it guesses at most $9+8+6=23$ vertices, and there are finitely many shapes of sequences. We write $G_{\bar a}$ for the graph left at the end; membership in $G_{\bar a}$ is defined by an $\FP$ formula in the guessed vertices (first-order formulas and the formulas $\Int$ of Lemma~\ref{lem:dist}, nested at most twice).

\begin{lemma}\label{lem:evenclean}
For every shortest even hole $C$ of a finite graph $G$ there is a cleaning sequence such that $G_{\bar a}$ contains $C$ and every worst shortcut across $C$ in $G_{\bar a}$ is shallow.
\end{lemma}
\begin{proof}
$C$ is a shortest even hole of every induced subgraph of $G$ that contains it. By Fact~\ref{fact:major}, no step or one step of kind M leaves a graph $\Gamma_1\supseteq C$ with no CKS-major vertex; then no induced subgraph of $\Gamma_1$ containing $C$ has one.

\emph{Step E.} Let $\Gamma\supseteq C$ be an induced subgraph of $G$ in which some worst shortcut $P=u$-$p_1$-$\cdots$-$p_k$-$v$ across $C$ is clear of even type, with attachment paths $Q_1,Q_2$ and anchors $q_1,q_2$. Take the step of kind E with $(v_1,\dots,v_4)=(p_1,p_k,q_1,q_2)$ and with $r_1,\dots,r_4$ the neighbors of $q_1$ and of $q_2$ in $C$; let $X$ be the deleted set. Let $R$ be any shortest path of $\Gamma$ between $p_1$ and $p_k$. By Fact~\ref{fact:reroute}, $P_R=u$-$p_1$-$R$-$p_k$-$v$ is a clear shortcut. Its attachment paths are $Q_1$ and $Q_2$: if $k=1$ then $P_R=P$, and otherwise they are determined by the neighbors of $p_1$ and of $p_k$ in $C$. So no vertex of $R$ is in $C$, and the vertices of $C$ with a neighbor in $R$ are those of $Q_1\cup Q_2$; as $Q_i$ consists of $q_i$ alone or of $q_i$ and its two neighbors in $C$, these vertices are among $q_1,q_2,r_1,\dots,r_4$. This holds for every $R$, so $Y^{\cup}\cap V(C)\subseteq\{r_1,\dots,r_4\}$; also $Z\cap V(C)=\{r_1,\dots,r_4\}$. Hence $X\cap V(C)=\emptyset$. Suppose $Q$ is a clear shortcut of even type across $C$ in $\Gamma-X$; by locality it is one in $\Gamma$. Fix one $R$ and apply Fact~\ref{fact:anchor} to $P_R$ and $Q$. Either an interior vertex of $Q$ belongs to or has a neighbor in $V(R)$; it is not in $C$, so it lies in $Y^{\cup}\setminus\{r_1,\dots,r_4\}\subseteq X$. Or $q_1$ or $q_2$ is an anchor of $Q$; then an interior vertex of $Q$ is adjacent to it and lies in $Z\setminus V(C)\subseteq X$. Both are impossible. So there is no clear shortcut of even type across $C$ in $\Gamma-X$.

\emph{Step O.} Let $\Gamma\supseteq C$ be an induced subgraph of $G$ in which some worst shortcut $P$ as above is clear of odd type, with attachment paths the edges $v_3v_4$ (adjacent to $p_1$) and $v_5v_6$. Take the step of kind O with $(v_1,v_2)=(p_1,p_k)$; let $X$ be the deleted set. As before, for every shortest path $R$ of $\Gamma$ between $p_1$ and $p_k$, no vertex of $R$ is in $C$ and the vertices of $C$ with a neighbor in $R$ are $v_3,\dots,v_6$; so $Y^{\cup}\cap V(C)=\{v_3,\dots,v_6\}$. No vertex of $C$ is adjacent to both ends of an edge of $C$. Hence $X\cap V(C)=\emptyset$. If $Q$ is a clear shortcut of odd type across $C$ in $\Gamma-X$, Fact~\ref{fact:anchor} for $P_R$ and $Q$ gives an interior vertex of $Q$ in $Y^{\cup}\setminus V(C)\subseteq X$, or one adjacent to both ends of $v_3v_4$ or of $v_5v_6$, which lies in $X$ as well; a contradiction. So there is no clear shortcut of odd type across $C$ in $\Gamma-X$.

\emph{The sequence.} If no worst shortcut across $C$ in $\Gamma_1$ is clear, every worst shortcut in $\Gamma_1$ is shallow by Fact~\ref{fact:worst}. If some worst shortcut in $\Gamma_1$ is clear of even type, Step E gives $\Gamma_2\supseteq C$ with no clear shortcut of even type. If no worst shortcut in $\Gamma_2$ is clear, we are done by Fact~\ref{fact:worst}; otherwise one is clear of odd type, and Step O on $\Gamma_2$ gives $\Gamma_3\supseteq C$ with no clear shortcut of odd type and, by locality, none of even type. As $\Gamma_3$ has no CKS-major vertex, every worst shortcut in $\Gamma_3$ is shallow by Fact~\ref{fact:worst}. If some worst shortcut in $\Gamma_1$ is clear and none of them is of even type, do the same with Step O first and Step E second. This is the proof of~\cite[4.5]{CKS05} with the two new steps.
\end{proof}

\subsection{The two tests}
For a graph $H$, let $\mathrm{L5}(H)$ be the statement that there are distinct $v_0,\dots,v_7\in V(H)$ with $3\le d_H(v_i,v_{i+1})<\infty$ for all $i$ (indices modulo $8$) and $\sum_id_H(v_i,v_{i+1})$ even, such that for every choice of shortest paths $P_i$ of $H$ between $v_i$ and $v_{i+1}$: for all $i$, $V(P_i)\cap V(P_{i+1})=\{v_{i+1}\}$ and no edge joins $V(P_i)\setminus\{v_{i+1}\}$ to $V(P_{i+1})\setminus\{v_{i+1}\}$; and for all $i,j$ with $j-i\notin\{0,1,7\}$ modulo $8$, $V(P_i)$ and $V(P_j)$ are anticomplete.

For $S\subseteq V(H)$ let $N_H[S]$ be the set of vertices that belong to or have a neighbor in $S$. Let $\mathrm{L4}(H)$ be the statement that there are pairwise distinct $u,v,x,y\in V(H)$ with $ux,vy$ edges, $uv$ not an edge and $d_H(x,y)<\infty$, such that, with
\[H'=H\bigl[\bigl(V(H)\setminus N_H[(I_H(u,v)\cup I_H(x,y))\setminus\{u,v\}]\bigr)\cup\{u,v\}\bigr],\]
$d_{H'}(u,v)<\infty$, $d_H(x,y)+d_{H'}(u,v)$ is even, and for every shortest path $P$ of $H$ between $x$ and $y$ and every shortest path $Q$ of $H'$ between $u$ and $v$: $V(P)\cap V(Q)=\emptyset$ and the only edges between $V(P)$ and $V(Q)$ are $ux$ and $vy$. The test of~\cite[Lemma~4]{CL22} deletes the closed neighborhood of two picked shortest paths; $H'$ deletes it for all of them.

\begin{lemma}\label{lem:tests}
Let $H$ be a finite graph.
\begin{enumerate}[(a)]
\item If $\mathrm{L4}(H)$ or $\mathrm{L5}(H)$ holds, then $H$ has an even hole.
\item If $H$ has no even hole on at most $22$ vertices and has a good shortest even hole, then $\mathrm{L5}(H)$ holds.
\item If $C$ is a shortest even hole of $H$ and some worst shortcut across $C$ in $H$ is shallow, then $\mathrm{L4}(H)$ holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\mathrm{L5}(H)$ holds, choose the paths $P_i$; their union is an induced cycle of even length at least $24$. If $\mathrm{L4}(H)$ holds, choose $P$ and $Q$; both are induced paths of $H$, and $u$-$x$-$P$-$y$-$v$-$Q$-$u$ is an induced cycle of even length $d_H(x,y)+2+d_{H'}(u,v)\ge1+2+2$, hence at least $6$.

(b) Take $v_0,\dots,v_7$ from Fact~\ref{fact:eight}. The distances are the $\len{C_i}\ge3$, with sum $\len{C}$. If $P_i$ and $P_{i+1}$ shared a vertex other than $v_{i+1}$, or an edge joined $V(P_i)\setminus\{v_{i+1}\}$ to $V(P_{i+1})\setminus\{v_{i+1}\}$, the graph $G[V(P_i)\cup V(P_{i+1})]$ would contain a path between $v_i$ and $v_{i+2}$ shorter than $\len{P_i}+\len{P_{i+1}}$. For non-consecutive $i,j$, the graph on $V(P_i)\cup V(P_j)$ is disconnected and $P_i,P_j$ are connected, so they are anticomplete.

(c) Let $P$ be a shallow worst shortcut with ends $u,v$, and let $C_1,C_2,x,y,C_3$ be as in Fact~\ref{fact:shallow}; here $\len{C_1}<\len{C_2}$ because $\len{C_1}=d_C(u,v)\le\len{P}+1<t/4+1\le t/2$. As $P$ is shallow, $P\cup C_2$ is a hole; if $\len{P}=\len{C_1}$ it would be an even hole of length $t$ and $P$ would be good. So $\len{P}=\len{C_1}-1\ge2$, and $u,x,y,v$ are distinct, with $u,v$ non-adjacent. By Fact~\ref{fact:shallow}(1),(2), $d_H(u,v)=\len{P}$ and, for every shortest path $P'$ of $H$ between $u$ and $v$, no interior vertex of $P'$ belongs to or has a neighbor in the interior of $C_2$; by (3),(4), $d_H(x,y)=\len{C_3}=\len{C_1}-2$ and, for every shortest path $P''$ of $H$ between $x$ and $y$, no interior vertex of $P''$ belongs to or has a neighbor in $V(C_2)$. As $C$ is a hole and $\len{C_1}\ge3$, the only neighbor of $x$ in $C_2$ is $u$ and the only neighbor of $y$ in $C_2$ is $v$. Hence no vertex of $I_H(u,v)\setminus\{u,v\}$ or of $I_H(x,y)$ belongs to $C_2$ or has a neighbor in the interior of $C_2$; and for every shortest path $P''$ between $x$ and $y$, $V(P'')\cap V(C_2)=\emptyset$ and the only edges between $V(P'')$ and $V(C_2)$ are $ux$ and $vy$. So $C_2$ is a path of $H'$ and $d_{H'}(u,v)\le\len{C_2}$. Let $P''$ be a shortest path of $H$ between $x$ and $y$ and $Q$ a shortest path of $H'$ between $u$ and $v$. The interior of $Q$ is disjoint from $V(P'')\subseteq I_H(x,y)$ and has no neighbor in it, by the definition of $H'$; as $u,v\in V(C_2)$, it follows that $V(P'')\cap V(Q)=\emptyset$ and the only edges between them are $ux,vy$. For the parity, let $P'$ be a shortest path of $H$ between $u$ and $v$. The interior of $Q$ is disjoint from the interior of $P'$ and has no neighbor in it, so $P'\cup Q$ is a hole of length $\len{P}+\len{Q}\le\len{C_1}-1+\len{C_2}<t$; it is therefore odd. So $d_H(x,y)+d_{H'}(u,v)=\len{P}-1+\len{Q}$ is even.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:further}(b)}
Let $\mathrm{SHORT22}$ say that $G$ has an even hole on at most $22$ vertices, and put
\[\varphi_{\mathrm{EH}}:=\mathrm{SHORT22}\vee\bigvee\exists\bar a\,\bigl(\mathrm{L4}(G_{\bar a})\vee\mathrm{L5}(G_{\bar a})\bigr),\]
the disjunction being over the shapes of cleaning sequences. The conditions on every choice of shortest paths in $\mathrm{L4}$ and $\mathrm{L5}$ relate vertices of two different families, and the graph $H'$ is defined from intervals; so by Lemmas~\ref{lem:allpaths} and~\ref{lem:dist}, $\varphi_{\mathrm{EH}}$ is an $\FP$ sentence (the parity of a sum of distances is a combination of the formulas $\Ev$, and $d\ge3$ is first-order). If $G\models\varphi_{\mathrm{EH}}$, then $G$ or an induced subgraph $G_{\bar a}$ has an even hole, by Lemma~\ref{lem:tests}(a). Conversely let $G$ have an even hole. If it has one on at most $22$ vertices, $\mathrm{SHORT22}$ holds. Otherwise let $C$ be a shortest even hole and $G_{\bar a}$ the graph of Lemma~\ref{lem:evenclean}; $C$ is a shortest even hole of $G_{\bar a}$, and $G_{\bar a}$ has no even hole on at most $22$ vertices. If $C$ is good in $G_{\bar a}$, $\mathrm{L5}(G_{\bar a})$ holds by Lemma~\ref{lem:tests}(b). Otherwise there is a bad shortcut across $C$ in $G_{\bar a}$, hence a worst one, which is shallow by Lemma~\ref{lem:evenclean}; so $\mathrm{L4}(G_{\bar a})$ holds by Lemma~\ref{lem:tests}(c). \qed

\section{Pyramids and prisms: proof of Theorem~\ref{thm:further}(c)}\label{sec:further}

A \emph{prism} consists of two vertex-disjoint triangles $\{a_1,a_2,a_3\}$, $\{b_1,b_2,b_3\}$ and three vertex-disjoint paths $P_i$ from $a_i$ to $b_i$, with no edges other than those of the triangles and the paths~\cite[Sect.~1]{MT05}. The second algorithm of Maffray and Trotignon for ``pyramid or prism''~\cite[Sect.~3]{MT05} picks nothing: for every triangle $\{b_1,b_2,b_3\}$ it forms the set $X_i$ of vertices adjacent to $b_i$ and to no other $b_j$, and the set $X$ of vertices adjacent to none of them, and answers yes if a vertex of some $X_i$ has a neighbor in each of the other two sets $X_j$, or if some connected component of $G[X]$ contains, for each $i$, a vertex with a neighbor in $X_i$. Their proof shows that the answer is yes if and only if $G$ contains a pyramid or a prism. The answer is the truth value of the $\FP$ sentence $\psi_{\mathrm{PP}}$ that states the existence of the triangle and of either such a vertex, or $h_1,h_2,h_3\in X$ with $h_i$ having a neighbor in $X_i$ and with $\Reach^{\mu}_{h_1}(h_2)$ and $\Reach^{\mu}_{h_1}(h_3)$ for the formula $\mu$ defining $X$. This proves the first half of Theorem~\ref{thm:further}(c); the second half is the sentence $\psi_{\mathrm{PP}}\wedge\neg\mathrm{PYR}$, by Lemma~\ref{lem:pyr}.

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems, and Claude Fable 5.2 wrote this text, supplying the proofs of Lemmas~\ref{lem:inv} and~\ref{lem:lpyr} and of Proposition~\ref{prop:lower} in the form given here. Claude Sonnet 5.5 helped read the cited papers. Separate runs of Claude Opus 5.5 and an OpenAI model through the Codex command-line tool checked the underlying proofs in the author's working files; a further Claude Opus 5.5 run read an earlier version of this text as a blind referee and found no mathematical error. The repairs found are applied in this version. These checks are not peer review.

\end{document}